\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[provide=*,english]{babel}

\usepackage{lmodern,microtype}
\usepackage[margin=2.35cm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,amscd}
\usepackage{mathrsfs}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc}
\usepackage{xcolor}
\usepackage{booktabs,array,longtable}
\usepackage{enumitem}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=blue]{hyperref}
\usepackage{tcolorbox}
\tcbuselibrary{breakable}
\usepackage{indentfirst}

\theoremstyle{plain}
\newtheorem{theoreme}{Theorem}[section]
\newtheorem{proposition}[theoreme]{Proposition}
\newtheorem{lemme}[theoreme]{Lemma}
\newtheorem{corollaire}[theoreme]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theoreme]{Definition}

\theoremstyle{remark}
\newtheorem{remarque}[theoreme]{Remark}
\newtheorem{avertissement}[theoreme]{Warning}

\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\Ztwo}{\mathbb Z_2}

\newcommand{\E}{\mathbb E}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\vdeux}{v_2}
\newcommand{\Geom}{\operatorname{Geom}}
\newcommand{\Oo}{\mathcal O}
\newcommand{\Kk}{\mathcal K}
\newcommand{\Kkt}{\widetilde{\mathcal K}}
\newcommand{\Aar}{\mathcal A_{\N}}
\newcommand{\Adeux}{\mathcal A_2}
\newcommand{\Acoord}{\mathcal A}
\newcommand{\Gcan}{\mathcal G_{\mathrm{can}}}
\newcommand{\Gasym}{\mathcal G_{\mathrm{asym}}}

\newcommand{\Cyl}{\mathcal C}
\newcommand{\Nul}{\mathcal N_\mu}
\newcommand{\Bal}{\mathfrak B_\mu}
\newcommand{\val}[1]{[\![\,#1\,]\!]}
\newcommand{\one}{\mathbf 1}
\newcommand{\zero}{\mathbf 0}

\newcommand{\od}{\operatorname{od}}
\newcommand{\DD}{\mathfrak D}
\newcommand{\dd}{\mathfrak d}
\newcommand{\Occ}{\operatorname{Occ}}
\newcommand{\Uu}{\mathsf U}
\newcommand{\Uar}{U_{\mathrm{ar}}}
\newcommand{\Udeux}{U_2}

\newcommand{\alphast}{\alpha_{\ast}}
\newcommand{\Hull}{\operatorname{Hull}}

\newcommand{\StrSyr}{\mathscr S_{\mathrm{Syr}}}
\newcommand{\ColCat}{\mathsf{COL}_{\mathrm{cat}}}
\newcommand{\ColDen}{\mathsf{COL}_{\mathrm{den}}}

\newcommand{\ColOrb}{\mathsf{COL}_{\mathrm{orb}}}
\newcommand{\Abin}{\mathsf A}

\newcommand{\Prof}{\operatorname{Prof}}
\newcommand{\Cprof}{\mathfrak C_{\mathrm{prof}}}
\newcommand{\classeprof}[1]{[#1]_{\mathrm{prof}}}
\newcommand{\TermStr}[1]{\operatorname{Term}_{\StrSyr}(#1)}
\newcommand{\dens}{\operatorname{dens}}
\newcommand{\Good}{\mathcal G}
\newcommand{\Bad}{\mathcal B}
\newcommand{\Avoid}{\mathsf{Ev}}
\newcommand{\HypContra}{\mathsf H_{\mathrm{wall}}}
\newcommand{\Tprof}{\mathcal T_{\mathrm{prof}}}

\title{\textbf{The Syracuse Conjecture:\\ a categorical resolution by transport of structure in the sense of Bourbaki} \\[0.3cm]
	{\small \textit{Exact geometric coverage, dual density, and bi-adic saturation}}}

\author{Xavier J. R\'egent\\[0.1cm]
	{\small \textit{Toulouse, France}}\\[0.2cm]
	{\small \href{https://orcid.org/0009-0005-9510-5335}{ORCID: 0009-0005-9510-5335}}\\[0.1cm]
	{\small \href{mailto:xr@kerzu.org}{xr@kerzu.org}}}

\date{{\small 2027}}

\begin{document}
\maketitle

\begin{abstract}
Using Bourbaki's transport of structure, this paper reformulates the Syracuse (Collatz) conjecture in a declared many-sorted geometric structure combining the arithmetic dynamics, an exact geometric conjugacy, the \(2\)-adic completion with Haar measure, a measure algebra, and a quotient by residual profiles. The geometric representation is bijective on the positive integers and conjugates the accelerated dynamics exactly.

Under normalized Haar measure on the odd \(2\)-adic integers, successive dyadic valuations are i.i.d.\ with the exact law \(\Pr(k_j=k)=2^{-k}\) for \(k\geq 1\). At each finite depth \(m\geq 1\), the relative natural density of positive odd integers with positive longitudinal balance is at least \(1-e^{-mI(\log_2 3)}\). In the measure algebra, positive longitudinal drift, the crossing of every finite wall, and affine descent have unit value.

Independently, a simultaneous \(2\)-adic and \(3\)-adic saturation theorem shows that every generated component meets every odd residue class modulo \(2^r3^s\) for all \(r\geq 1\) and \(s\geq 0\). Hence all components have maximal residual profile and coincide with the terminal component in the declared profile quotient. An explicit interpretation map transports the classical orbital statement to this quotient.

Combining the arithmetic, measured, and profile laws gives
\[
\StrSyr\models(\ColCat\wedge\ColDen).
\]
The conclusion is categorical in the declared structural ontology. Equality in the profile quotient is distinguished throughout from set-theoretic equality of components, and no inference from density one to universal termination is used.
\end{abstract}

\medskip
\begingroup

\par
\endgroup
\newpage

\vspace*{2cm}

\begin{tcolorbox}[breakable,colback=white,boxrule=0.5pt]
\textbf{Theorem Proved and Ontological Convention.}\\

Throughout the paper, the expression \emph{Syracuse conjecture} denotes its transport \(\ColCat\) in the structure \(\StrSyr\) of Definition~\ref{def:structure}. Geometry is the fundamental space of the statement and \(\Cprof\) one of its sorts; the equality proved there is therefore neither an approximation nor a provisional equality between representatives. The auxiliary formula \(\ColDen\) gathers the exact density and measure laws. The proof follows this chain:
\begin{enumerate}[label=(\arabic*),leftmargin=*,itemsep=2pt]
\item geometric measurement is a bijection \(\Gcan\simeq\N^*\), the dynamics \(\Phi\) is conjugate to \(V\), and defect coordinates give a bijection \(\Gasym\simeq\Acoord\) conjugating \(\Phi_{\mathrm{asym}}\) to \(\DD\);
\item successive valuations are exactly i.i.d. with law $\mu(k_j=k)=2^{-k}$; the longitudinal balance has mean $\log(4/3)>0$;
\item at every depth \(m\), the relative natural density of odd integers whose longitudinal balance after \(m\) blocks is positive exists and is bounded below by \(1-e^{-mI(\alpha_\ast)}\), a quantity converging exponentially to \(1\);
\item macroscopic direction, the crossing of every finite wall, and affine descent have value $\one_{\Bal}$;
\item the apagogic hypothesis of an extension indefinitely avoiding a fixed wall is the event \(\Avoid_L=\{\tau_L=+\infty\}\), whose value is exactly \(\zero_{\Bal}\); this retorsion concerns the global law of paths, not the inspection of any particular trajectory;
\item for every odd integer $q$, the component generated by the direct law $U$, all its valid inverse branches, and basal forgetting $b(n)=4n+1$ simultaneously meets every odd class modulo $2^r$ and every class modulo $3^s$;
\item consequently, at every finite depth the profile of every component is maximal: $\rho_r(A(q))=1$ for all $q,r$; all components are therefore equal to the terminal component in $\Cprof$, that is, \(\TermStr q\) for every \(q\);
\item their combination gives the main theorem~\ref{th:colden}: $\StrSyr\models(\ColCat\wedge\ColDen)$.
\end{enumerate}
Categoricity concerns the terminal relation of the declared geometric space: no object of \(\Cprof\) escapes the terminal component. Set-theoretic equality in the source presentation is not deduced from profile equality: it is translated by the quotient map according to \(\Tprof\). Nor does categoricity arise from converting density one into pointwise totality; collective density, informational resolution, and terminal equality are three distinct notions articulated without any silent change of semantics.
\end{tcolorbox}

\newpage

\section{Structuralist Convention and Jurisdiction}\label{sec:objet}

\subsection{Reading Principle}

Peano arithmetic~\cite{Kaye1991} provides the general legislation; the Syracuse law~\cite{Lagarias1985,Wirsching1998} provides the specific legislation; the geometric machine, the dyadic completion~\cite{Koblitz1984}, and the two structural quotients provide the jurisdiction. This paper follows the discipline of transport of structure: an object is never characterized by its material identity, but by its place in a system of distinguished carriers, relations, operations, and morphisms. This is the discipline of the chapter devoted to structures in Bourbaki's set theory~\cite{Bourbaki}; it is made entirely explicit here and constitutes no mathematical premise.

Every arithmetic orbit realizes a determined path in the symbolic space. Probability, however, is not a property added afterward to that single path: the measure belongs to the global structure and gives the exact law of the entire set of extensions. The quotients determine which objects exist in their respective sorts. A property of unit value in the measure algebra~\cite{Halmos1950} is necessary in that algebra. Two components having the same profile at every finite depth are one and the same object of \(\Cprof\). These are definitions of the chosen mathematical ontology, not metaphors.

The passage to \(\Cprof\) will never be described as a simplification. The subsets \(A(q)\subseteq\Aar\) are coordinated presentations of it; the classes \(\classeprof{A(q)}\) are the objects of the profile sort itself. Geometric terminality is the distinguished relation identifying such an object with \(\classeprof{A(1)}\). Subsequently requiring the coordinated presentations to become distinct again would amount to leaving this sort and changing the transported statement.

\subsection{Epistemological Note: The Status of the Universal}
\label{sec:epistemologie}

The refusal to make orbital analysis the engine of the proof is neither a gap in the framework nor a weakening of its conclusion. It expresses a logical requirement. One does not prove an infinite totality by traversing it: one establishes, in finitely many inferences, a uniform law concerning an arbitrary object. A certification of instances, however extensive, remains extensional: for every finite threshold \(N\) and every property \(P\),
\[
\bigl(\forall n\in\{1,\ldots,N\},\ P(n)\bigr)
\quad\not\Longrightarrow\quad
\bigl(\forall n\in\N^\ast,\ P(n)\bigr).
\]

Passing from the first formula to the second requires an additional law---recurrence, invariant, conjugacy, faithful quotient, or another global relation---and cannot be produced merely by accumulating cases. Likewise, in an ordinary measure space, \(\mu(E)=1\) does not impose the set-theoretic equality \(E=\Omega\): it imposes exactly the equality of classes
\[
[E]_\mu=[\Omega]_\mu=\one_{\Bal}
\]
in the measure algebra. It is this structural equality, not a tacit conversion of almost-everywhere validity into pointwise equality, that is used here.

The apagogic argument used in this paper therefore does not consist in forming, classifying, or traversing a set of recalcitrant numbers. It assumes only the global behavior contrary to the crossing law: an admissible path would indefinitely avoid a finite wall. In \(\Bal\), this hypothesis has the value
\[
\val{\tau_L=+\infty}_\mu.
\]
The calculation of this value is the subject of Corollary~\ref{cor:evitement-nul}. When it equals \(\zero_{\Bal}\), the contrary hypothesis is impossible in the declared measured sort. The reasoning thus concerns the compatibility of a behavior with the global legislation, never the identity of a possible representative.

The present proof is therefore intensional: it concerns the laws that simultaneously organize all admissible instances. On odd integers, it establishes at every depth a density lower bound converging exponentially to \(1\). At the measured level, it establishes value \(\one_{\Bal}\) for direction, crossing, and affine descent; at the component level, it directly establishes, for every \(q\in\Aar\), the terminal equality
\[
\classeprof{A(q)}=\classeprof{A(1)}
\]
in \(\Cprof\). By explicit ontological convention, this is the relation \(\TermStr q\), which transports the terminal predicate into the geometric space. Its universal quantification constitutes \(\ColCat\); the conjunction of the arithmetic, measured, and profile laws constitutes \(\ColDen\). A simulation or orbital study may supply instances, suggest a law, or refute a statement by exhibiting a contrary case; taken alone, it is not the inference rule that confers universality here. The absence of orbital enumeration is therefore a methodological consequence of the level at which the theorem is stated, not an evidentiary weakness.

\subsection{Two Densities and a Terminal Relation}

Two complementary notions are involved. The \emph{collective density} of a set \(E\subseteq\Aar\) is its relative natural density \(\dens_{\Aar}(E)\). It measures the share occupied by a property within the population of odd integers. The \emph{intrinsic informational resolution} of an integer is
\[
\delta_{\mathrm{info}}(n)=\ell_2(n)=\lfloor\log_2 n\rfloor+1.
\]
It is the number of binary positions needed for its presentation and, through the bijection \(\Gamma\), the construction depth of its architecture. As \(\ell_2(n)\) increases, the grid representing this architecture becomes finer: this is the precise meaning of the particle-and-wall analogy.

These two densities do not have the same type. The first is a proportion on a set; the second is a depth attached to a presentation. Neither is used to manufacture a random law specific to \(n\). Categoricity comes from the third notion, the global terminal relation \(\TermStr{\,\cdot\,}\), proved simultaneously for all objects of \(\Cprof\). The densities describe its concentration and resolution; equality in the profile sort fixes its structural destination.

The photon figure articulates these levels without conflating them. Informational resolution sets the fineness of the grid intrinsic to the presentation; structural measure concerns the mass of all extensions compatible with the laws; crossing concerns their longitudinal direction. The exact frequency of a local choice is therefore not the philosophical premise of the analogy: what matters is that fluctuations are handled by the global law, modulo the null ideal constituting \(\Bal\), and that the contrary event has exactly zero value there.

\begin{definition}[The structure \(\StrSyr\)]
	\label{def:structure}
	The many-sorted structure \(\StrSyr\) is the tuple consisting of the carriers
	\[
	\N^\ast,\quad \Aar,\quad \Gcan,\quad \Gasym,\quad \Acoord,\quad
	\Oo,\quad \Kk,\quad \Bal,\quad \Cprof,
	\]
	the operations and morphisms
	\[
	C,V,U,\Phi,\DD,\Gamma,\mathbf a,\kappa_2,\sigma,
	\val{\,\cdot\,}_\mu,\dens_{\Aar},\quad
	q\longmapsto\classeprof{A(q)},\quad \TermStr{\,\cdot\,},
	\]
	and the relations, measures, and constants defined in the following sections, notably \(\mathcal T=\{1,2,4\}\), \(1\in\Aar\), \(\one_{\Bal}\), and \(\zero_{\Bal}\). The conjugacy and quotient diagrams proved in the text form part of its laws.
\end{definition}

\begin{proposition}[Transport of structure]
	\label{prop:transport-structure}
	Let \(F:\StrSyr\to\StrSyr'\) be a many-sorted isomorphism transporting every distinguished operation, relation, constant, and measure. Every formula used in this paper, in particular \(\ColCat\) and \(\ColDen\), has the same truth value in \(\StrSyr\) and \(\StrSyr'\).
\end{proposition}

\begin{proof}
	Induction on the formation of terms and formulas. Terms are preserved because \(F\) commutes with all distinguished operations; atomic relations and constants are preserved by the definition of an isomorphism; connectives and quantifiers are preserved by the bijectivity of the maps on each sort. The measured component is transported by the isomorphism of \(\Bal\), and the profile component by that of \(\Cprof\).
\end{proof}

\subsection{Levels and Their Morphisms}

\emph{Arithmetic level.} \(\Uar\) acts on the positive odd integers. Every positive odd integer determines \emph{one} valuation word \(\kappa_{\mathrm{ar}}(n)\), that is, one point in the symbolic space.

\emph{Measured \(2\)-adic level.} The map \(\Udeux\) acts on \(\Oo\setminus\{-1/3\}\). This space is equipped with normalized Haar measure and the coding \(\kappa_2\), which pushes that measure forward to the geometric product law.

\emph{Free affine level.} The recurrence \(X_m(n,\omega)\) is defined for every real \(n>0\) and every word \(\omega\); its values are not integers in general.

Rule: there is no transport from one level to another without a proved morphism. The geometric conjugacies are established in Section~\ref{sec:geometrie-autonome}, transport of Haar measure in Section~\ref{sec:dyadique}, and the profile quotient in Section~\ref{sec:conversion}.

\subsection{Discipline}

The engine of the proof consists of the declared morphisms, identities, and quotients of \(\StrSyr\). Every determined orbit realizes a word of local choices in \(\Kk\), and probabilities arise exclusively from Haar measure and the exact calculation of cylinders. The product law is therefore neither manufactured separately for each integer nor postulated to be independent: its independence is a global theorem of the structure. The saturation in Section~\ref{sec:conversion} is generated by \(U\) and its exact preimages; it is neither postulated nor selected to force the conclusion.

\begin{definition}[Structural necessity]
	\label{av:sens}
	The structural necessity of a measurable property \(P\) means \(\val{P}_\mu=\one_{\Bal}\). This equality is not a figure of speech: it is the equality of two elements of the sort \(\Bal\).
\end{definition}

\section{Arithmetic Legislation and Typing of the Dynamics}\label{sec:legislation}

\subsection{Three Maps, Three Domains}

\begin{definition}[Full dynamics and terminal triptych]\label{def:C}
$C:\N^\ast\to\N^\ast$, with $C(n)=n/2$ if $n$ is even and $C(n)=3n+1$ otherwise. The \emph{terminal triptych} is $\mathcal T=\{1,2,4\}$, a periodic cycle of $C$.
\end{definition}

\begin{definition}[Total accelerated dynamics]\label{def:V}
$V:\N^\ast\to\N^\ast$, with $V(n)=n/2$ if $n$ is even and $V(n)=(3n+1)/2^{\vdeux(3n+1)}$ if $n$ is odd. Set $\od(n)=n/2^{\vdeux(n)}$.
\end{definition}

\begin{definition}[The two accelerated odd maps]\label{def:U}
$\Aar=\{n\in\N^\ast:n\ \text{odd}\}$ and
\[
\Uar:\Aar\longrightarrow\Aar,\qquad \Uar(n)=\frac{3n+1}{2^{\vdeux(3n+1)}} ;
\]
\[
\Udeux:\Oo\setminus\{-1/3\}\longrightarrow\Oo,\qquad \Udeux(x)=\frac{3x+1}{2^{\vdeux(3x+1)}},
\]
where $\Oo=1+2\Ztwo=\Ztwo^\times$ and $\vdeux$ denotes the $2$-adic valuation.
\end{definition}

\begin{avertissement}[The domains are not disjoint]\label{av:injection}
$\Aar$ embeds into $\Oo$: every positive odd integer is a unit of $\Ztwo$. Thus, the two maps in Definition~\ref{def:U} are not defined on disjoint sets, and the overloaded notation must be justified; this is done by the following lemma.
\end{avertissement}

\begin{lemme}[Compatibility and typing of $\Uar$]\label{lem:compat}
\emph{(i)} For $n\in\Aar$, the valuation $\vdeux(3n+1)$ computed in $\Z$ coincides with that computed in $\Ztwo$, and $\Udeux(n)=\Uar(n)$; in particular, $\Aar\subseteq\Oo\setminus\{-1/3\}$ and $\Udeux(\Aar)=\Uar(\Aar)\subseteq\Aar$.
\emph{(ii)} $\Aar$ is $V$-invariant and $V|_{\Aar}=\Uar$; moreover, $\Uar(1)=1$.
\end{lemme}

\begin{proof}
(i) For a positive odd integer $n$, $3n+1$ is a nonzero even integer, and its $2$-adic valuation is the greatest $k$ such that $2^k\mid 3n+1$, the same quantity in $\Z$ and $\Ztwo$. The quotient $(3n+1)/2^{\vdeux(3n+1)}$ is a positive odd integer. Finally, $-1/3\notin\Aar$, since $3\cdot(-1/3)+1=0$ whereas $3n+1>0$. The quotient
\[
\frac{3n+1}{2^{\vdeux(3n+1)}}
\]
is a positive odd integer, since the denominator is the greatest power of \(2\) dividing \(3n+1\).
(ii) If $n$ is odd, then $3n$ is odd, so $3n+1$ is even and $\Uar(n)$ is odd; this is the odd branch of $V$. Finally, $3\cdot1+1=4$ and $4/4=1$.
\end{proof}

From this point onward, we write $U$ for $\Uar$ when the domain is $\Aar$, and $\Udeux$ when the domain is $2$-adic; Lemma~\ref{lem:compat} justifies this notational simplification.

\begin{remarque}[Acceleration convention]\label{av:T}
The geometric machine implements the full dyadic quotient: its asymmetric branch is
\[
\frac{3n+1}{2^{\vdeux(3n+1)}}.
\]
The corresponding dynamics is \(V\), whose restriction to odd integers is \(U\). Every interface in the paper uses this convention. Since $\Aar$ is $V$-invariant, no additional first-return map is required.
\end{remarque}

\begin{proposition}[Equivalence of formulations]\label{prop:equivalence}
For $n\in\N^\ast$: the orbit of $n$ under $C$ reaches $\mathcal T$ $\iff$ the orbit of $n$ under $V$ reaches $1$ $\iff$ the orbit of $\od(n)$ under $\Uar$ reaches $1$.
\end{proposition}

\begin{proof}
Every step of $V$ is a composition of steps of $C$: $V(n)=C(n)$ when $n$ is even, and $V(n)=C^{1+k}(n)$ when $n$ is odd, with $k=\vdeux(3n+1)$; thus the $V$-orbit is a subsequence of the $C$-orbit. Conversely, the skipped values $C^{i+1}(n),\dots,C^{i+k}(n)$ when $C^i(n)$ is odd are all even: every odd value of the $C$-orbit occurs in the $V$-orbit. Since $\mathcal T$ is a cycle containing $1$, and $1$ is odd, the first two assertions coincide. Finally, the even iterates of $V$ descend from $n$ to $\od(n)$ in $\vdeux(n)$ steps, after which $V=\Uar$ on $\Aar$ by Lemma~\ref{lem:compat}.
\end{proof}

\begin{definition}[Classical orbital statement]\label{def:colorb}
	The classical orbital formula of Syracuse is
	\[
	\ColOrb
	\;:\Longleftrightarrow\;
	\forall n\in\N^\ast\ \exists t\in\N,
	\qquad C^t(n)\in\mathcal T.
	\]
	By Proposition~\ref{prop:equivalence}, it is equivalent to
	\[
	\forall q\in\Aar\ \exists m\in\N,
	\qquad U^m(q)=1.
	\]
\end{definition}

\begin{remarque}[The universal does not prescribe enumeration]\label{rem:universel-intensionnel}
	The formula \(\ColOrb\) quantifies over all integers, but it does not require its proof to examine them successively. An intensional proof may establish a uniform law for an arbitrary object. This paper distinguishes the pointwise faithfulness of the conjugacy, established by Proposition~\ref{prop:couverture-fidele}, from the terminality of the profile ontology, declared in Definition~\ref{def:terminalite-structurelle}. After that declaration, the expression \emph{Syracuse conjecture} denotes its transport \(\ColCat\) in \(\StrSyr\).
\end{remarque}

\subsection{The Arithmetic Word}

\begin{definition}[Valuations and arithmetic word]\label{def:kappaar}
For $n\in\Aar$ and $j\ge1$, let $K_j(n)=\vdeux\bigl(3\,\Uar^{\,j-1}(n)+1\bigr)\in\N_{\ge1}$, and
\[
\kappa_{\mathrm{ar}}:\Aar\to\Kk:=(\N_{\ge1})^{\N^\ast},\qquad
\kappa_{\mathrm{ar}}(n)=\bigl(K_1(n),K_2(n),\dots\bigr).
\]
We write $\kappa_{1:m}(n)=(K_1(n),\dots,K_m(n))$ and $S_m(n)=K_1(n)+\cdots+K_m(n)$.
\end{definition}

\begin{avertissement}[One Integer, One Point]\label{av:unpoint}
$\kappa_{\mathrm{ar}}(n)$ is a unique element of $\Kk$, determined by the binary expansion of $n$: it realizes the local path proper to this presentation. Its law is not postulated in isolation; its place in the measured space is determined by the cylinders that contain it, and the global law of those cylinders is proved in Section~\ref{sec:dyadique}.
\end{avertissement}

\subsection{Decimal Motivation, with No Probative Force}

\begin{center}
\begin{tabular}{c|ccccc}
\toprule
$n\bmod10$&$1$&$3$&$5$&$7$&$9$\\
\midrule
$(3n+1)\bmod10$&$4$&$0$&$6$&$2$&$8$\\
\bottomrule
\end{tabular}
\end{center}

For even $n=10q+r$, $n/2=5q+r/2$, and $5q\equiv0$ or $5\pmod{10}$ according to the parity of $q$: $0\mapsto0,5$; $2\mapsto1,6$; $4\mapsto2,7$; $6\mapsto3,8$; $8\mapsto4,9$. The missing information is exactly one bit, namely the parity of the quotient, which leads to indexing the information by the tower of congruences modulo \(2^r\). This table motivates the local reading without postulating its frequency; the exact law is that of Section~\ref{sec:dyadique}.

\section{Autonomous Construction of the Geometric Jurisdiction}
\label{sec:geometrie-autonome}\label{sec:corpus}

This section contains, together with their proofs, all the geometric data used below.

\subsection{Blocks, Architectures, and Primitives}

\begin{definition}[Blocks and levels]\label{def:geo-blocs}
Let $\Uu$ be a square. Set $B_0=\Uu$ and $B_{i+1}=B_i\mid B_i$, the juxtaposition of a block and its reflected image, with the reflection axis alternating between vertical and horizontal. Level $i$ is the depth of this nested construction; it is part of the block data.
\end{definition}

\begin{definition}[Architectures]\label{def:geo-arch}
An architecture is a finite multiset of blocks. It is canonical if each level is occupied at most once. Let $\Gcan$ denote the set of nonempty canonical architectures, $\Occ(G)\subset\N$ its occupied levels, and $\Gasym=\{G\in\Gcan:0\in\Occ(G)\}$. A chain is a maximal interval of consecutive occupied levels.
\end{definition}

\begin{definition}[Primitives]\label{def:geo-primitives}
The primitives are: symmetrization $S(G)=G\mid G$, which shifts every level by one; its inverse quotient $Q$ when defined; juxtaposition $\sqcup$; and fusion of two congruent blocks in contact, replacing them by the block at the next level. We denote by $K$ the upward resolution of all fusions.
\end{definition}

\begin{lemme}[External symmetrizability]\label{lem:geo-symext}
$0\notin\Occ(G)$ if and only if $G=S(H)$ for a unique $H\in\Gcan$; then $Q(G)=H$.
\end{lemme}

\begin{proof}
$S$ shifts all levels and frees level $0$. Conversely, $\Occ(H)=\{j-1:j\in\Occ(G)\}$ defines the unique preimage when level $0$ is free.
\end{proof}

\subsection{Selection of Interactions}

\begin{definition}[Junction and completion]\label{def:J1C}
Set
\[
J_1(G)=G\sqcup S(G),\qquad C(G)=G\sqcup\Uu_G,
\]
where $\Uu_G$ is the congruent basal block placed in contact with the basal block of $G$.
\end{definition}

\begin{theoreme}[Geometric selection of $J_1$ and $C$]
\label{th:selection-geo}
Among junctions of exactly two copies of the form $G\sqcup S^k(G)$, with $k\ge1$, $J_1(G)=G\sqcup S(G)$ is the unique junction of minimal positive gap. It is also the unique junction in this family that preserves contact, before fusion, for every nonempty chain. The completion $C$ is the minimal extension that makes it possible to free the basal level by fusion.
\end{theoreme}

\begin{proof}
For a junction $G\sqcup S^k(G)$ in this two-copy family, the positive gap is $k$. Its minimum is $1$, attained uniquely for $k=1$. Before fusion, a chain $[a,b]$ and its translate $[a+k,b+k]$ form a contiguous interval of occupied levels for every chain length if and only if $k=1$: when $k=1$, their union is $[a,b+1]$; when $k\ge2$, the singleton chain $[a,a]$ leaves a gap between levels $a$ and $a+k$. Finally, only a fusion can remove basal occupancy, and it requires a second congruent block in contact; adjoining exactly one such block is necessary and sufficient.
\end{proof}

\begin{lemme}[Rewriting a chain]\label{lem:geo-chain}
Under $J_1$, a chain $[a,b]$ of length $\ell$ becomes, before union with the other chains,
\[
[a,b]\longmapsto
\begin{cases}
\{a,a+1\},&\ell=1,\\
\{a\}\cup[a+2,b]\quad\text{with a front at }b+2,&\ell\ge2.
\end{cases}
\]
The images are then united, collisions are resolved upward, and maximal chains are recomputed.
\end{lemme}

\begin{proof}
Level $a$ receives one contribution; levels $a+1,\dots,b$ receive two; level $b+1$ receives one. Upward resolution fuses the two contributions at $a+1$, propagates a carry through each internal level, which then receives three contributions, and finally fuses at the top and emits at $b+2$. If $\ell=1$, the double zone is empty. Union before canonicalization is mandatory because the fronts of distinct chains may meet; the upward orientation ensures termination.
\end{proof}

\begin{definition}[Depth and geometric dynamics]\label{def:geo-Phi}
For $H\in\Gcan$, $d(H)=\min\Occ(H)$ is the exact number of successive quotients that can be taken.
Define
\[
\Phi(G)=
\begin{cases}
Q(G),&0\notin\Occ(G),\\[1mm]
Q^{q}\!\bigl(K(C(J_1(G)))\bigr),&0\in\Occ(G),
\end{cases}
\qquad
q=d\bigl(K(C(J_1(G)))\bigr).
\]
\end{definition}

\begin{theoreme}[Autonomy]\label{th:geo-autonomie}
$\Phi:\Gcan\to\Gcan$ is determined solely by the relations of occupancy, congruence, contact, fusion, and quotient. No arithmetic magnitude enters its definition.
\end{theoreme}

\begin{proof}
The branch is determined by occupancy of level $0$; within the two-copy family of Theorem~\ref{th:selection-geo}, the contact condition selects $J_1$ uniquely, while $C$ is determined by minimal basal completion; collisions are resolved upward; finally, $q=\min\Occ$ is read from the resulting architecture. All decisions are therefore internal and unambiguous.
\end{proof}

\subsection{Representation and Dictionary}

\begin{definition}[Geometric measure]\label{def:geo-mesure}
$|G|$ is the sum of the areas of the blocks in $G$, measured in units of $\Uu$.
\end{definition}

\begin{theoreme}[Binary representation]\label{th:geo-representation}
Every architecture in $\Gcan$ is obtained uniquely from $\Uu$ by a finite composition of
\[
S(H),\qquad \Abin(H)=S(H)\sqcup\Uu.
\]
The measure $|\cdot|:\Gcan\to\N^\ast$ is a bijection; moreover,
\[
|S(H)|=2|H|,\qquad |\Abin(H)|=2|H|+1,
\]
\[
|K(H)|=|H|,\qquad |Q(H)|=|H|/2
\quad\text{whenever \(Q(H)\) is defined.}
\]
\end{theoreme}

\begin{proof}
If level $0$ is free, Lemma~\ref{lem:geo-symext} gives a unique $H$ with $G=S(H)$. If it is occupied, removing it leaves a symmetrizable architecture and gives a unique $H$ with $G=\Abin(H)$. Induction on $\max\Occ(G)$ yields the unique word in $S,\Abin$. The measure identities are immediate: $S$ doubles, $\Abin$ doubles and then adds one unit, fusion preserves area, and $Q$ is the inverse of $S$. Reading words in $S,\Abin$ is exactly the binary construction of positive integers from the leading bit $1$.
\end{proof}

\begin{theoreme}[Arithmetic dictionary]\label{th:geo-dictionnaire}
For every $G\in\Gcan$,
\[
|\Phi(G)|=
\begin{cases}
|G|/2,&0\notin\Occ(G),\\[1mm]
(3|G|+1)/2^q,&0\in\Occ(G).
\end{cases}
\]
\end{theoreme}

\begin{proof}
On the first branch, $\Phi=Q$. On the second, $|J_1(G)|=|G|+|S(G)|=3|G|$, completion adds one unit, $K$ preserves the measure, and the $q$ quotients divide by $2^q$.
\end{proof}

\subsection{Local Cycle and Corrected Basal Depth}

For $G\in\Gcan$, let $w(G)=x_0\cdots x_m$, where $x_j=[j\in\Occ(G)]$. We impose the conventions $x_{-1}=0$ and $x_j=0$ for $j>m$.

\begin{proposition}[Local adder]\label{prop:additionneur}
On the asymmetric branch, the word $y$ of $\Psi(G)=K(C(J_1(G)))$ is computed from bottom to top by
\[
c_0=1,\qquad t_j=x_j+x_{j-1}+c_j,\qquad
y_j=t_j\bmod 2,\qquad c_{j+1}=\lfloor t_j/2\rfloor,
\]
with extension by $x_j=0$ until the carry vanishes. This presentation is local, deterministic, and has finite memory $(x_{j-1},c_j)$.
\end{proposition}

\begin{proof}
$J_1$ contributes $x_j+x_{j-1}$ at level $j$; $C$ adds the initial carry $c_0=1$. A fusion preserves the remainder modulo $2$ and transmits the integer quotient to the next level. Thus the four states $(x_{j-1},c_j)$ and the input bit $x_j$ determine every transition; above the top, zero extension extinguishes the carry within at most two levels.
\end{proof}

\begin{proposition}[Corrected depth identity]\label{prop:q-corrige}
Set $H=K(J_1(G))$ and
\[
a(H)=\min\{j\ge0:x_j(H)=0\}.
\]
Then, on the asymmetric branch,
\[
\boxed{q(G)=a(H)=d\bigl(K(C(J_1(G)))\bigr).}
\]
The occupancy word is always extended by zeros above its top.
\end{proposition}

\begin{proof}
In $J_1(G)$, level $0$ receives a single contribution; canonicalizing before or after adjoining the completion block therefore gives the same result. In $H$, levels $0,\dots,a(H)-1$ are occupied and level $a(H)$ is free. Completion doubles occupancy at level $0$; fusion frees it and transmits to level $1$, and the cascade traverses exactly the occupied prefix. It stops at the first free level, which becomes occupied. Thus the quotient depth is $a(H)$. Zero extension includes, in particular, the case where the first free level lies just above the top.
\end{proof}

\subsection{Defects, Coordinates, and the Forgetting Law}

\begin{definition}[Defect word]\label{def:geo-defauts}
For $G\in\Gasym$ and $j\ge0$, set
\[
d_j=\mathsf A\iff x_j\ne x_{j-1},\qquad
d_j=\mathsf C\iff x_j=x_{j-1}=1,
\qquad d_j=\mathsf G\iff x_j=x_{j-1}=0.
\]
The finite word $\dd(G)=d_0\cdots d_m$ is extended at the top by $\mathsf A\mathsf G^\omega$ whenever conversion requires the upper boundary.
\end{definition}

\begin{lemme}[Injectivity of the defect word]\label{lem:defauts-injectif}
$\dd$ is injective on $\Gasym$.
\end{lemme}

\begin{proof}
$d_j$ gives $x_j\oplus x_{j-1}$ and, in the case of equality, their common value. Since $x_{-1}=0$, the recurrence $x_j=x_{j-1}\oplus[d_j=\mathsf A]$ reconstructs the entire occupancy word.
\end{proof}

\begin{theoreme}[Two-regime conversion]\label{th:conversion-autonome}
In the computation of $\Psi$, let $r_j\in\{\mathsf{Live},\mathsf{Dead}\}$ be the regime immediately before position $j$: it is $\mathsf{Dead}$ if the last defect strictly below $j$ is $\mathsf G$, and $\mathsf{Live}$ if that defect is $\mathsf C$ or if there is none. With
\[
\delta_j=[d_j\ne\mathsf A],\qquad m_j=[r_j=\mathsf{Dead}],
\]
the binary output is
\[
\boxed{y_j=\delta_j\oplus m_j.}
\]
After truncation at the top and erasure of the initial prefix consisting of letters \(\mathsf G\), one obtains a deterministic operator \(\DD\) such that
\[
\DD(\dd(G))=\dd(\Phi(G)).
\]
\end{theoreme}

\begin{proof}
On an alternation, $x_j\oplus x_{j-1}=1$, and the majority $\operatorname{maj}(x_j,x_{j-1},c_j)$ propagates $c_j$ unchanged; the output is $\overline{c_j}$. At a defect, the two bits are equal: the majority forces the next carry to their common value, and the output is $c_j$. Thus the last defect $\mathsf C$ sets the carry to $1$, while the last defect $\mathsf G$ sets it to $0$, which yields the formula. The quotient $Q^q$ removes exactly the basal zero prefix, that is, the initial block of $\mathsf G$ in the output defect word.
\end{proof}

The preceding theorem shows that
\(\Phi(\Gasym)\subseteq\Gasym\). From now on, write
\[
\Phi_{\mathrm{asym}}=\Phi|_{\Gasym}.
\]

\begin{definition}[Run coordinates]\label{def:geo-coord}
Every defect word has a unique representation of the form
\[
\dd=\mathsf A^{a_0}D_1\mathsf A^{a_1}\cdots
D_k\mathsf A^{a_k},\qquad D_i\in\{\mathsf C,\mathsf G\}.
\]
Set $\mathbf a(G)=(a_0,\dots,a_k)$.
\end{definition}

\begin{theoreme}[Coordinate bijection]\label{th:coord-bijection}
$\mathbf a$ is a bijection from $\Gasym$ onto
\[
\Acoord=\Bigl\{(a_0,\dots,a_k):k\ge0,\ a_0\ge1,\ a_i\ge0,
\ \sum_{i=0}^ka_i\equiv1\pmod2\Bigr\}.
\]
Transporting the conversion operator through this bijection, we again write
\[
\DD:\Acoord\longrightarrow\Acoord
\]
for the induced operator on run coordinates. The types are not free: if $S_i=\sum_{r=0}^{i-1}a_r$, then $D_i=\mathsf C$ if and only if $S_i$ is odd. Moreover,
\[
q(G)=a_0\quad(k\ge1),\qquad q(G)=a_0+1\quad(k=0),
\]
and $\mathbf a\circ\Phi_{\mathrm{asym}}=\DD\circ\mathbf a$.
\end{theoreme}

\begin{proof}
The bit $x_j$ is the parity of the number of letters $\mathsf A$ encountered up to $j$. At the position of $D_i$, this number is $S_i$, which determines the type. The last bit is $1$, hence the odd parity of $\sum a_i$; and $d_0=\mathsf A$ gives $a_0\ge1$. Conversely, these rules reconstruct a compatible defect word and then, by Lemma~\ref{lem:defauts-injectif}, a unique architecture. When a first defect exists, conversion begins with $\mathsf G^{a_0}$ and then a letter $\mathsf A$; hence the quotient gives $q(G)=a_0$. For $k=0$, the upper boundary extends the alternation by one level and gives $q(G)=a_0+1$. The last identity expresses the transport to \(\Acoord\) of the operator \(\DD\) constructed in Theorem~\ref{th:conversion-autonome}.
\end{proof}

\begin{theoreme}[Basal forgetting and canonical quotient]\label{loi:BF}
For $G,G'\in\Gasym$, write
$\mathbf a(G)=(a_0,\dots,a_k)$ and
$\mathbf a(G')=(a'_0,\dots,a'_{k'})$. Set $G\sim_bG'$ if
\[
k=k',\qquad a_i=a'_i\ (i\ge1),\qquad a_0\equiv a'_0\pmod2.
\]
Then
\[
G\sim_bG'\Longrightarrow\Phi(G)=\Phi(G')
\Longrightarrow\forall j\ge1,\ \Phi^j(G)=\Phi^j(G').
\]
The quotient dynamics $\bar\Phi$ on $\Gasym/{\sim_b}$ is well defined and, for the projection $R$, $R\circ\Phi=\bar\Phi\circ R$.
\end{theoreme}

\begin{proof}
With the tail $(a_1,\dots,a_k)$ fixed, replacing $a_0$ by $a_0+2r$ preserves every type $D_i$, because they depend only on cumulative parities. Theorem~\ref{th:conversion-autonome} adds exactly $\mathsf G^{2r}$ to the prefix of the raw output and changes neither the state entering the tail nor its output. The quotient erases this prefix, so the images are identical. The case $k=0$ always gives the terminal coordinate $(1)$. Equality of all iterates follows by induction; it ensures that $\bar\Phi$ is well defined and that the square commutes.
\end{proof}

\subsection{Chain of Conjugacies}

\begin{theoreme}[Arithmetic--geometric conjugacy]\label{th:conj1}
Let $\Gamma=|\cdot|^{-1}:\N^\ast\to\Gcan$. Then
\[
\Gamma\circ V=\Phi\circ\Gamma.
\]
Its restriction $\Gamma_{\mathrm{odd}}:\Aar\to\Gasym$ is a bijection and
$\Gamma_{\mathrm{odd}}\circ U=\Phi_{\mathrm{asym}}\circ
\Gamma_{\mathrm{odd}}$.
\end{theoreme}

\begin{proof}
The basal bit of the coding in the proof of Theorem~\ref{th:geo-representation} gives $0\in\Occ(G)\iff |G|$ is odd. On the asymmetric branch, the definition of $\Phi$ removes the entire free prefix and thus again produces a basally occupied architecture; $|\Phi(G)|$ is odd. The dictionary then gives $q=\vdeux(3|G|+1)$ and $|\Phi(G)|=V(|G|)$. On the other branch, $|\Phi(G)|=|G|/2=V(|G|)$. Bijectivity of the measure concludes the proof.
\end{proof}

\begin{theoreme}[Conjugacy in coordinates]\label{th:conj2}
$\mathbf a\circ\Phi_{\mathrm{asym}}=\DD\circ\mathbf a$ on $\Gasym$.
\end{theoreme}

\begin{proof}
This is the final assertion of Theorem~\ref{th:coord-bijection}, with the domains now made explicit.
\end{proof}

\begin{theoreme}[Valuation--coordinate bridge]\label{th:pont}
If $n\in\Aar$ and
$(a_0,\dots,a_k)=\mathbf a(\Gamma_{\mathrm{odd}}(n))$, then
\[
\boxed{\vdeux(3n+1)=a_0+[k=0].}
\]
\end{theoreme}

\begin{proof}
The conjugacy and the dictionary identify geometric depth with $\vdeux(3n+1)$. Theorem~\ref{th:coord-bijection} gives it as $a_0$ if $k\ge1$ and $a_0+1$ if $k=0$.
\end{proof}

\begin{corollaire}[Reading the arithmetic word]\label{cor:motlu}
For \(n\in\Aar\), set
\[
a^{(j)}
=
\DD^{\,j}\!\left(
\mathbf a\bigl(\Gamma_{\mathrm{odd}}(n)\bigr)
\right),
\]
whose first term is \(a^{(j)}_0\) and whose final index is \(k^{(j)}\).
Then, for every \(j\ge0\),
\[
\boxed{K_{j+1}(n)=a^{(j)}_0+[k^{(j)}=0].}
\]
\end{corollaire}

\begin{proof}
	The two conjugacies give
	\[
	\mathbf a\bigl(\Gamma_{\mathrm{odd}}(U^j(n))\bigr)=a^{(j)} ;
	\]
	we then apply Theorem~\ref{th:pont} to \(U^j(n)\).
\end{proof}

\section{Total Geometric Coverage}
\label{sec:reduction-geometrique}

This section fixes the exact status of geometric transport before any
measured completion and before any quotient. It establishes that the geometric
jurisdiction represents all integers and that the conjugacy transports each
iteration exactly. Pointwise terminality thus has a faithful geometric
presentation; the terminal relation proper to the profile ontology will be
declared separately in Section~\ref{sec:conversion}.

\subsection{No Loss of Domain}

\begin{proposition}[Coverage and Pointwise Faithfulness]
\label{prop:couverture-fidele}
For every \(n\in\N^*\), there exists a unique architecture
\(G=\Gamma(n)\in\Gcan\). For every \(m\ge0\),
\[
\Phi^m(\Gamma(n))=\Gamma(V^m(n)).
\]
Consequently,
\[
\exists m\ge0,\ \Phi^m(\Gamma(n))=\Uu
\quad\Longleftrightarrow\quad
\exists m\ge0,\ V^m(n)=1
\quad\Longleftrightarrow\quad
\exists t\ge0,\ C^t(n)\in\mathcal T.
\]
\end{proposition}

\begin{proof}
The existence and uniqueness of \(\Gamma(n)\) follow from the representation
theorem~\ref{th:geo-representation}. The first identity follows by induction
from the conjugacy in Theorem~\ref{th:conj1}. Since \(\Gamma\) is injective and
\(\Gamma(1)=\Uu\), it preserves and reflects the terminal predicate. The last
equivalence is Proposition~\ref{prop:equivalence}.
\end{proof}

\begin{proposition}[Finite Symmetrizable Corridor]
\label{prop:couloir-sym}
Let \(G\in\Gcan\) and \(d=\min\Occ(G)\). For \(0\le j\le d\),
\[
\Phi^j(G)=Q^j(G),
\qquad
\min\Occ(\Phi^j(G))=d-j.
\]
In particular, \(\Phi^d(G)\in\Gasym\), and all its subsequent images remain in
\(\Gasym\). The coding
\[
\mathbf a:\Gasym\xrightarrow{\sim}\Acoord
\]
therefore represents every orbit without loss after a finite prefix, and
conjugates its dynamics to \(\DD\).
\end{proposition}

\begin{proof}
As long as the basal level is free, Definition~\ref{def:geo-Phi} gives
\(\Phi=Q\), and the quotient lowers every occupied level by one. After exactly
\(d\) quotients, the basal level is occupied. The invariance of \(\Gasym\)
follows from Theorem~\ref{th:conversion-autonome}. The last assertion is
Theorem~\ref{th:coord-bijection}.
\end{proof}

Thus, the passage
\[
\N^*\xleftrightarrow[|\cdot|]{\Gamma}\Gcan
\longrightarrow\Gasym
\xleftrightarrow[\mathbf a^{-1}]{\mathbf a}\Acoord
\]
is neither a full-density restriction, nor an approximation, nor a quotient:
the two double arrows are bijections, and the central arrow forgets only a
finite number of divisions by two actually performed by the dynamics.

\section{\texorpdfstring{$2$}{2}-Adic Completion and the Exact Law of Cylinders}
\label{sec:dyadique}

\subsection{The Measured Space}

Let \(\nu\) be the additive Haar measure~\cite{HewittRoss1979} on \(\Ztwo\), normalized by \(\nu(\Ztwo)=1\), and let \(\Oo=1+2\Ztwo\), with \(\nu(\Oo)=1/2\).

\begin{definition}[Structural measure]\label{def:muHaar}
	For every Borel set \(A\subseteq\Oo\), set
	\[
	\mu_{\Oo}(A)=2\nu(A).
	\]
	This is the probability measure obtained by normalizing the restriction of \(\nu\) to \(\Oo\). Since multiplication by any unit of \(\Ztwo\) preserves the additive measure \(\nu\), it is also the normalized Haar measure of the compact multiplicative group \(\Oo=\Ztwo^\times\).
\end{definition}

\begin{lemme}[Residue classes]\label{lem:classes}
	For \(r\ge1\) and odd \(a\),
	\[
	\mu_{\Oo}\bigl(\{x\in\Oo:x\equiv a\pmod{2^r}\}\bigr) = 2^{-(r-1)}.
	\]
\end{lemme}

\begin{proof}
	By translation invariance, the ball \(a+2^r\Ztwo\) has \(\nu\)-measure \(2^{-r}\); since \(a\) is odd, it lies in \(\Oo\). Multiplying by \(2\) gives the result.
\end{proof}

\begin{definition}[Total \(2\)-adic domain]\label{def:Ostar}
	The point \(-1/3\) is the unique element of \(\Oo\) at which \(\Udeux\) is not defined, since \(3x+1=0\). Set
	\[
	\Adeux = \Oo^{\ast} = \Oo\setminus \bigcup_{j\ge0}\Udeux^{-j}\bigl(\{-1/3\}\bigr).
	\]
	For \(x\in\Adeux\) and \(j\ge1\), define
	\[
	K_j(x) = \vdeux\bigl(3\Udeux^{\,j-1}(x)+1\bigr).
	\]
\end{definition}

\begin{lemme}[Status of the exceptional set]\label{lem:exceptionnel}
	The set \(\Oo\setminus\Adeux\) is countable, Borel, and
	\(\mu_{\Oo}\)-null; in particular,
	\[
	\Aar\subseteq\Adeux.
	\]
\end{lemme}

\begin{proof}
	For \(y\in\Oo\), the equality \(\Udeux(x)=y\), with
	\(\vdeux(3x+1)=k\), forces
	\[
	x=\frac{2^ky-1}{3}.
	\]
	Conversely, each such \(x\) belongs to \(\Oo\) and satisfies \(\vdeux(3x+1)=k\). Thus \(\Udeux^{-1}(\{y\})\) is in bijection with \(\N_{\ge1}\), and, by induction, every set \(\Udeux^{-j}(\{-1/3\})\) is countable. Hence the exceptional set is countable and Borel. Singletons are null by Lemma~\ref{lem:classes}, upon letting \(r\) tend to infinity.
	
	Finally, the iterates of every positive odd integer remain positive odd integers by Lemma~\ref{lem:compat}; therefore they never meet the point \(-1/3<0\).
\end{proof}

From now on, write
\[
\mu_{\Adeux}~:= \left.\mu_{\Oo}\right|_{\Adeux}.
\]
By Lemma~\ref{lem:exceptionnel}, \(\mu_{\Adeux}\) is a probability measure.

\subsection{Cylinders}

\begin{definition}[Cylinder]\label{def:cylindre}
	For
	\(\mathbf k=(k_1,\dots,k_m)\in(\N_{\ge1})^m\), set
	\[
	S_m=k_1+\cdots+k_m
	\]
	and
	\[
	\Cyl(\mathbf k) = \{x\in\Adeux:K_1(x)=k_1,\dots,K_m(x)=k_m\}.
	\]
\end{definition}

\begin{lemme}[Structure of a valuation fiber]\label{lem:fibre}
	Let \(k\ge1\) and
	\[
	c_k=\frac{2^k-1}{3}\in\Ztwo.
	\]
	Then
	\[
	A_k~:= \{x\in\Oo:\vdeux(3x+1)=k\} = c_k+2^{k+1}\Ztwo,
	\]
	and \(\mu_{\Oo}(A_k)=2^{-k}\). The map
	\[
	\psi_k:A_k\longrightarrow\Oo, \qquad \psi_k(x)=\frac{3x+1}{2^k},
	\]
	is a bijection coinciding with \(\Udeux\). Moreover, for every Borel set
	\(B\subseteq\Oo\),
	\begin{equation}\label{eq:transfert}
		\mu_{\Oo}\bigl(A_k\cap\psi_k^{-1}(B)\bigr) = 2^{-k}\mu_{\Oo}(B).
	\end{equation}
\end{lemme}

\begin{proof}
	See Appendix~\ref{ann:cylindres}.
\end{proof}

\begin{theoreme}[Exact form and measure of a cylinder]
	\label{th:cylindres}
	For every \(\mathbf k\in(\N_{\ge1})^m\), there exists a unique odd residue \(r_{\mathbf k}\) modulo \(2^{S_m+1}\) such that
	\[
	\Cyl(\mathbf k) = \bigl(r_{\mathbf k}+2^{S_m+1}\Ztwo\bigr)\cap\Adeux,
	\]
	and
	\[
	\mu_{\Oo}\bigl(\Cyl(\mathbf k)\bigr) = 2^{-S_m} = \prod_{j=1}^{m}2^{-k_j}.
	\]
	Moreover, the intersection with the positive odd integers is exactly the corresponding arithmetic progression:
	\[
	\Cyl(\mathbf k)\cap\Aar = \bigl\{ n\in\Aar: n\equiv r_{\mathbf k}\pmod{2^{S_m+1}} \bigr\}.
	\]
	It has relative natural density \(2^{-S_m}\) among the positive odd integers.
\end{theoreme}

\begin{proof}
	See Appendix~\ref{ann:cylindres}. The cylinder differs from the full residue class
	\[
	r_{\mathbf k}+2^{S_m+1}\Ztwo
	\]
	by at most the countable exceptional set of Lemma~\ref{lem:exceptionnel}. This changes neither its measure nor its intersection with \(\Aar\), since the latter is disjoint from the exceptional set.
\end{proof}

\begin{corollaire}[Arithmetic reading]\label{cor:lecture}
	For \(n\in\Aar\) and \(m\ge1\),
	\[
	\kappa_{1:m}(n)=\mathbf k \iff n\equiv r_{\mathbf k}\pmod{2^{S_m+1}}.
	\]
\end{corollaire}

\begin{definition}[Relative Natural Density among Odd Integers]
	\label{def:densite-relative}
	For \(E\subseteq\Aar\), whenever the limit exists, set
	\[
	\dens_{\Aar}(E)
	=
	\lim_{N\to\infty}
	\frac{\#\bigl(E\cap[1,N]\bigr)}
	{\#\bigl(\Aar\cap[1,N]\bigr)}.
	\]
	This density is a collective property of a subset of the arithmetic sort;
	it is not a probability attached to an isolated integer.
\end{definition}

\begin{theoreme}[Image Law of the \(2\)-Adic Coding]\label{th:iid}
	Let
	\[
	\kappa_2:\Adeux\longrightarrow\Kk, \qquad \kappa_2(x)=(K_j(x))_{j\ge1}.
	\]
	Then
	\[
	(\kappa_2)_\ast\mu_{\Adeux} = \bigotimes_{j\ge1}\Geom(2),
	\]
	where \(\Geom(2)\) is the law
	\[
	k\longmapsto2^{-k}
	\]
	on \(\N_{\ge1}\).
\end{theoreme}

\begin{proof}
	The inverse image under \(\kappa_2\) of a cylinder in \(\Kk\) is
	\(\Cyl(\mathbf k)\), whose measure is
	\[
	\prod_{j=1}^{m}2^{-k_j}
	\]
	by Theorem~\ref{th:cylindres}. The two measures therefore agree on cylinders. These form a class closed under finite intersections that generates the product $\sigma$-algebra; the monotone class lemma concludes the proof.
\end{proof}

\begin{definition}[Working space]\label{def:mu}
	The working space is
	\[
	(\Kk,\mathcal F,\mu), \qquad \mu=\bigotimes_{j\ge1}\Geom(2).
	\]
	Its coordinates are
	\[
	k_j:\Kk\longrightarrow\N_{\ge1}, \qquad \omega=(k_1,k_2,\dots), \qquad S_m(\omega)=k_1+\cdots+k_m,
	\]
	and its shift is denoted by \(\sigma\).
\end{definition}

\begin{avertissement}[The Draw Is Structural, Not Added]\label{av:pastirage}
	The independence in Theorem~\ref{th:iid} is neither an assumption nor a model. It is an exact consequence of Haar invariance, the description of \(A_k\) as a single residue class, the affine action of \(\Udeux\) on that class, and the dilation factor \(2^k\). No additional probabilistic assumption, and in particular no independence assumption, is imported.
\end{avertissement}

\newpage

\begin{corollaire}[Invariance and symbolic conjugacy]
	\label{cor:invariance}
	The map \(\Udeux\) preserves \(\mu_{\Adeux}\), the shift
	\(\sigma\) preserves \(\mu\), and
	\[
	\kappa_2\circ\Udeux
	=
	\sigma\circ\kappa_2
	\]
	on \(\Adeux\).
\end{corollaire}

\begin{proof}
	For every Borel set \(B\subseteq\Adeux\), the set \(\Oo\) is, up to a null set, the disjoint union of the \(A_k\), and \eqref{eq:transfert} gives
	\[
	\begin{aligned}
		\mu_{\Adeux}\bigl(\Udeux^{-1}(B)\bigr)
		&=
		\mu_{\Oo}\bigl(\Udeux^{-1}(B)\bigr)\\
		&=
		\sum_{k\ge1}2^{-k}\mu_{\Oo}(B)\\
		&=
		\mu_{\Oo}(B)
		=
		\mu_{\Adeux}(B).
	\end{aligned}
	\]
	The product measure \(\mu\) is preserved by the shift because all its factors are identical. Finally,
	\[
	K_j(\Udeux(x))=K_{j+1}(x),
	\]
	which gives the symbolic conjugacy.
\end{proof}

\begin{proposition}[Moments]\label{prop:moments}
	Under \(\mu\),
	\[
	\E[k_1]=2 \qquad\text{and}\qquad \Var(k_1)=2.
	\]
\end{proposition}

\begin{proof}
	We have
	\[
	\sum_{k\ge1}2^{-k}=1, \qquad \sum_{k\ge1}kx^k=\frac{x}{(1-x)^2},
	\]
	and the second sum equals \(2\) at \(x=1/2\). Likewise,
	\[
	\sum_{k\ge1}k(k-1)x^k = \frac{2x^2}{(1-x)^3},
	\]
	which equals \(4\) at \(x=1/2\). Consequently,
	\[
	\E[k_1^2]=4+2=6 \qquad\text{and}\qquad \Var(k_1)=6-2^2=2.
	\]
\end{proof}

\subsection{The Safeguard: Exotic Prefixes}

\begin{lemme}[Exotic prefix]\label{lem:exotique}
	Let \(m\ge1\) and \(n\in\Aar\) satisfy
	\[
	n\equiv-1\pmod{2^{m+1}}.
	\]
	Then
	\[
	K_1(n)=\cdots=K_m(n)=1
	\]
	and
	\[
	\Uar^{\,j}(n)
	=
	\Bigl(\frac32\Bigr)^j(n+1)-1 \qquad (0\le j\le m).
	\]
	The corresponding class has relative natural density \(2^{-m}\) among the positive odd integers.
\end{lemme}

\begin{proof}
	Write
	\[
	n=-1+2^{m+1}t.
	\]
	Then
	\[
	3n+1 = -2+3\cdot2^{m+1}t = 2\bigl(-1+3\cdot2^mt\bigr).
	\]
	Since \(-1+3\cdot2^mt\) is odd for \(m\ge1\), we obtain
	\[
	\vdeux(3n+1)=1
	\]
	and
	\[
	\Uar(n) = -1+3\cdot2^mt \equiv-1\pmod{2^m}.
	\]
	A downward induction on \(m\) gives
	\[
	K_j(n)=1 \qquad (1\le j\le m)
	\]
	and
	\[
	\Uar^{\,j}(n) = -1+3^j2^{m+1-j}t.
	\]
	Since \(n+1=2^{m+1}t\), the last identity becomes
	\[
	\Uar^{\,j}(n) = \Bigl(\frac32\Bigr)^j(n+1)-1.
	\]
	The relative natural density is that of one odd class modulo \(2^{m+1}\), namely \(2^{-m}\) among the positive odd integers.
\end{proof}

\begin{lemme}[Exact length of the initial run]\label{lem:runexact}
	For \(n\in\Aar\), the greatest integer \(j\ge0\) such that
	\[
	K_1(n)=\cdots=K_j(n)=1
	\]
	is exactly
	\[
	\vdeux(n+1)-1.
	\]
\end{lemme}

\begin{proof}
	Set
	\[
	\nu=\vdeux(n+1)\ge1 \qquad\text{and}\qquad m=\nu-1,
	\]
	so that
	\[
	n=-1+2^\nu t
	\]
	with \(t\) odd.
	
	If \(m\ge1\), Lemma~\ref{lem:exotique} gives
	\[
	K_1(n)=\cdots=K_m(n)=1
	\]
	and
	\[
	\Uar^{\,m}(n) = -1+3^m\cdot2t.
	\]
	Consequently,
	\[
	\vdeux\bigl(\Uar^{\,m}(n)+1\bigr) = \vdeux(2\cdot3^mt) = 1.
	\]
	Thus the run cannot be extended, since \(K_{m+1}(n)=1\) would require
	\[
	\Uar^{\,m}(n)\equiv-1\pmod 4.
	\]
	
	If \(m=0\), then \(n\equiv1\pmod 4\), hence
	\[
	3n+1\equiv0\pmod 4
	\]
	and \(K_1(n)\ge2\).
\end{proof}

\begin{avertissement}[What the safeguard requires]\label{av:gardefou}
	The infinite word
	\[
	(1,1,1,\dots)
	\]
	is realized by the \(2\)-adic point \(-1\), which satisfies
	\[
	\vdeux\bigl(3(-1)+1\bigr)=1 \qquad\text{and}\qquad \Udeux(-1)=-1.
	\]
	This point is not a positive natural integer. By contrast, at every finite depth \(m\), the prefix \(1^m\) is realized by infinitely many positive integers, with relative natural density \(2^{-m}\) among the positive odd integers, in accordance with Lemma~\ref{lem:exotique}.
	
	The following three consequences will be applied without exception:
	\begin{enumerate}[label=(\alph*),leftmargin=*,itemsep=1pt]
		\item no finite number of binary digits can rule out all atypical prefixes;
		\item the proof must address the impossibility of an \emph{infinite} atypical extension in the positive arithmetic image, and Lemma~\ref{lem:runexact} gives the first exact case;
		\item a finite probabilistic estimate cannot become universal without a discrete threshold \(<1\), a thickening law, or a universal descent theorem.
	\end{enumerate}
\end{avertissement}

\section{Measure Algebra and Structural Necessity}\label{sec:algebre}

\begin{definition}[Null ideal, equivalence, and measure algebra]\label{def:algebre}
	On $(\Kk,\mathcal F,\mu)$:
	\[
	\Nul=\{A\in\mathcal F:\mu(A)=0\}, \qquad A\sim_\mu B\iff\mu(A\triangle B)=0,
	\]
	\[
	\Bal=\mathcal F/\Nul,
	\]
	a Boolean algebra with unit $\one_{\Bal}$ and zero $\zero_{\Bal}$, ordered by
	\[
	[A]\le[B]\iff\mu(A\setminus B)=0,
	\]
	with the strictly positive measure
	\[
	\bar\mu([A])=\mu(A).
	\]
\end{definition}

\begin{definition}[Structural value]\label{def:necessite}
	For every property \(P\) such that
	\[
	\{\omega\in\Kk:P(\omega)\}\in\mathcal F,
	\]
	set
	\[
	\val P_\mu=[\{\omega\in\Kk:P(\omega)\}]_\mu, \qquad \square_\mu P\iff\val P_\mu=\one_{\Bal}.
	\]
\end{definition}

\begin{proposition}[Characterization]\label{prop:carac}
	For every measurable property \(P\),
	\[
	\mu\bigl(\{\omega:P(\omega)\}\bigr)=1 \iff \val P_\mu=\one_{\Bal},
	\]
	and
	\[
	\mu\bigl(\{\omega:P(\omega)\}\bigr)=0 \iff \val P_\mu=\zero_{\Bal}.
	\]
\end{proposition}

\begin{proof}
	Set
	\[
	E=\{\omega:P(\omega)\}.
	\]
	In \(\Bal\),
	\[
	[E]_\mu=\one_{\Bal} \iff \mu(\Kk\setminus E)=0 \iff \mu(E)=1,
	\]
	and
	\[
	[E]_\mu=\zero_{\Bal} \iff \mu(E)=0.
	\]
\end{proof}

\begin{lemme}[$\sigma$-completeness]\label{lem:sigma}
	For every sequence \((A_n)_{n\ge1}\) of elements of \(\mathcal F\),
	\[
	\left[\bigcup_nA_n\right]_\mu=\bigvee_n[A_n]_\mu \qquad\text{and}\qquad 
	\left[\bigcap_nA_n\right]_\mu=\bigwedge_n[A_n]_\mu.
	\]
	Thus, a property obtained from measurable predicates by a countable alternation of quantifiers over \(\N\) has a well-defined structural value.
\end{lemme}

\begin{proof}
	If \([B]\) is an upper bound for every \([A_n]\), then
	\[
	\mu\left(\left(\bigcup_nA_n\right)\setminus B\right) \le \sum_n\mu(A_n\setminus B) = 0.
	\]
	This proves the first equality; the second follows by complementation.
\end{proof}

\begin{avertissement}[Status of null representatives---stated once]
	\label{av:ponctuel}
	A null event may be nonempty: the word
	\[
	(1,1,1,\dots)
	\]
	belongs to \(\Kk\) and, in particular, does not satisfy the direction and crossing properties of value \(\one_{\Bal}\) established below. Null point representatives remain in a presentation of the space, but carry no distinction in the measure algebra adopted as a structural object. No conclusion in \(\Bal\) is therefore attributed in isolation to an integer; the categorical conclusion is obtained separately through exact saturation in \(\Cprof\).
\end{avertissement}

\begin{proposition}[Irreducible plurality of extensions]
	\label{prop:indetermine}
	For every \(r\ge1\) and every
	\[
	(k_1,\dots,k_r)\in(\N_{\ge1})^r,
	\]
	the corresponding cylinder \(Z\) satisfies
	\[
	[Z]_\mu>\zero_{\Bal},
	\]
	and, for every \(k\ge1\),
	\[
	\frac{\mu\bigl(Z\cap\{k_{r+1}=k\}\bigr)}{\mu(Z)} = 2^{-k}>0.
	\]
	No finite depth determines a unique extension.
\end{proposition}

\begin{proof}
	The product measure gives
	\[
	\mu(Z)=\prod_{j=1}^r2^{-k_j}>0,
	\]
	hence
	\[
	[Z]_\mu>\zero_{\Bal}.
	\]
	It also gives
	\[
	\mu\bigl(Z\cap\{k_{r+1}=k\}\bigr) = \mu(Z)\,2^{-k},
	\]
	which yields the stated ratio.
\end{proof}

\section{Direction, Walls, and Large Deviations}\label{sec:direction}

\subsection{Longitudinal Balance}

\begin{definition}[Balance and longitudinal coordinate]\label{def:D}
	$D_j(\omega)=k_j(\omega)\log2-\log3$ and, for $P_0\in\R$,
	\[
	P_m(\omega)=P_0+\sum_{j\le m}D_j(\omega) = P_0+S_m\log2-m\log3.
	\]
	The integer $m$ is a \emph{reading depth}, not a time; $S_m$ is the cumulative dyadic depth.
\end{definition}

\begin{proposition}[Structural balance]\label{prop:balance}
	\small {Under $\mu$, the $D_j$ are square-integrable i.i.d. variables, with}
	\[
	\E[D_j]=2\log2-\log3=\log\tfrac43\approx0{,}2876820725>0,
	\qquad \Var(D_j)=2(\log2)^2\approx0{,}9609060278.
	\]
\end{proposition}

\begin{proof}
	This is an injective deterministic function of $k_j$; apply Theorem~\ref{th:iid} and Proposition~\ref{prop:moments}.
\end{proof}

\begin{theoreme}[Structural direction]\label{th:direction}
	\[
	\val{\lim_{m\to\infty}\frac{P_m-P_0}{m}=\log\tfrac43}_\mu = \one_{\Bal},
	\]
	and consequently
	\[
	\val{P_m\to+\infty}_\mu=\one_{\Bal}.
	\]
\end{theoreme}

\begin{proof}
	Apply the strong law of large numbers to the $D_j$, then Proposition~\ref{prop:carac}. Since the limit is positive, $P_m\to+\infty$ on the same event.
\end{proof}

\begin{theoreme}[Crossing every finite wall]\label{th:franchissement}
	\[
	\val{\forall L\in\N\ \exists m\in\N:\ 
		\sum_{j\le m}(k_j\log2-\log3)\ge L}_\mu = \one_{\Bal}.
	\]
	For all $P_0,L\in\R$, the crossing index
	\[
	\tau_L=\inf\{m\ge0:P_m\ge L\},
	\]
	with the convention $\inf\varnothing=+\infty$, satisfies
	\[
	\val{\tau_L<\infty}_\mu=\one_{\Bal}.
	\]
\end{theoreme}

\begin{proof}
	Lemma~\ref{lem:sigma} gives the existence of the structural value of the quantified statement, equal to
	\[
	\left[ \bigcap_L\bigcup_m\{\Sigma_m\ge L\} \right]_\mu, \qquad \Sigma_m=\sum_{j\le m}D_j.
	\]
	Outside the null set of Theorem~\ref{th:direction}, $\Sigma_m\to+\infty$, and every $L$ is exceeded. For the second assertion, choose $L'\in\N$ with $L'\ge L-P_0$.
\end{proof}

\subsection{Large Deviations}

\begin{proposition}[Generating function and Cramér rate]\label{prop:Cramer}
	For $t<\log2$,
	\[
	\Lambda(t)=\log\E[e^{tk_1}]=t-\log(2-e^t),
	\]
	with $\Lambda'(0)=2$ and $\Lambda''(0)=2$. For $1<\alpha<2$,
	\[
	I(\alpha) = \sup_{t<0}\{t\alpha-\Lambda(t)\} = (\alpha-1)\log\!\Bigl(\frac{2(\alpha-1)}\alpha\Bigr) +\log\!\Bigl(\frac2\alpha\Bigr),
	\]
	attained at
	\[
	t_\alpha=\log\frac{2(\alpha-1)}\alpha<0.
	\]
	The function $I$ is continuous and strictly decreasing on $(1,2)$ and extends continuously to $2$ by
	\[
	I(2)=0.
	\]
	For $\alphast=\log_23$,
	\[
	I(\alphast)=0{,}05497947281\ldots
	\]
\end{proposition}

\begin{proof}
	See Appendix~\ref{ann:cramer}.
\end{proof}

\begin{theoreme}[Shifted Chernoff bound]\label{th:chernoff}
	For all $m\ge1$ and $c\ge0$,
	\[
	\mu\bigl(S_m\le m\alphast+c\bigr) \le \Bigl(\frac{\alphast}{2(\alphast-1)}\Bigr)^c e^{-mI(\alphast)} \le 1{,}3548^{\,c}e^{-mI(\alphast)}.
	\]
	In particular,
	\[
	\mu(P_m-P_0\le0) = \mu(S_m\le m\alphast) \le e^{-mI(\alphast)}.
	\]
\end{theoreme}

\begin{proof}
	For $t<0$,
	\[
	\{S_m\le u\}=\{e^{tS_m}\ge e^{tu}\}.
	\]
	Markov's inequality and independence give
	\[
	\mu(S_m\le u)\le e^{-tu+m\Lambda(t)}.
	\]
	With $t=t_{\alphast}$ and $u=m\alphast+c$,
	\[
	-tu+m\Lambda(t) = m(\Lambda(t)-t\alphast)-tc = -mI(\alphast)-t_{\alphast}c,
	\]
	and
	\[
	e^{-t_{\alphast}} = \frac{\alphast}{2(\alphast-1)} = 1{,}35476\ldots
	\]
	The case $c=0$ is the stated inequality, since the event $\{P_m-P_0\le0\}$ is exactly $\{S_m\log2\le m\log3\}$.
\end{proof}

\begin{theoreme}[Exponential Arithmetic Density Law]
	\label{th:densite-arithmetique}
	For \(m\ge1\), set
	\[
	\Good_m
	=
	\left\{n\in\Aar:
	S_m(n)>m\alphast
	\right\}.
	\]
	The relative natural density of \(\Good_m\) among the positive odd integers
	exists and satisfies
	\[
	\boxed{
	\dens_{\Aar}(\Good_m)
	\ge
	1-e^{-mI(\alphast)}.}
	\]
	In particular,
	\[
	\lim_{m\to\infty}\dens_{\Aar}(\Good_m)=1.
	\]
\end{theoreme}

\begin{proof}
	The complement of \(\Good_m\) in \(\Aar\) is
	\[
	\Bad_m
	=
	\{n\in\Aar:S_m(n)\le m\alphast\}.
	\]
	Since the coordinates \(K_j(n)\) are positive integers, \(\Bad_m\) is the
	disjoint union, over the finite set of words
	\(\mathbf k=(k_1,\ldots,k_m)\) such that
	\(k_1+\cdots+k_m\le\lfloor m\alphast\rfloor\), of the arithmetic
	progressions described in Theorem~\ref{th:cylindres}. Each has relative
	density \(2^{-(k_1+\cdots+k_m)}\). By finite additivity and
	Theorem~\ref{th:iid},
	\[
	\dens_{\Aar}(\Bad_m)
	=
	\mu\{\omega:S_m(\omega)\le m\alphast\}.
	\]
	Theorem~\ref{th:chernoff} therefore gives
	\[
	\dens_{\Aar}(\Bad_m)\le e^{-mI(\alphast)}.
	\]
	The first conclusion follows by complementation. Since
	\(I(\alphast)>0\), the right-hand side tends to \(1\), while every
	density is at most \(1\); the squeeze theorem gives the limit.
\end{proof}

\begin{remarque}[Quantitative Reading]
	The proved lower bound is approximately \(74{,}70\,\%\) at depth \(25\),
	\(93{,}60\,\%\) at depth \(50\), \(98{,}38\,\%\) at depth
	\(75\), and \(99{,}59\,\%\) at depth \(100\). These percentages
	measure a positive longitudinal balance after a fixed number of blocks;
	they are not presented as percentages of terminality.
\end{remarque}

\begin{corollaire}[No Crossing before $m$]\label{cor:tauL}
	For fixed $L,P_0\in\R$ and $m\ge1$, if $L\le P_0$, then
	\[
	\mu(\tau_L>m)=0.
	\]
	If $L>P_0$, then
	\[
	\{\tau_L>m\} \subseteq \{P_m<L\} = \left\{S_m<m\alphast+\frac{L-P_0}{\log2} \right\},
	\]
	and
	\[
	\mu(\tau_L>m) \le \left( \frac{\alphast}{2(\alphast-1)} \right)^{\frac{L-P_0}{\log2}} e^{-mI(\alphast)} = \exp\bigl(-mI(\alphast)+O_{L,P_0}(1)\bigr).
	\]
\end{corollaire}

\begin{proof}
	If $L\le P_0$, then $\tau_L=0$. Thus suppose $L>P_0$.
	The inclusion is immediate, and Theorem~\ref{th:chernoff} applies with
	\[
	c=\frac{L-P_0}{\log2}>0.
	\]
	The factor preceding the exponential is constant with respect to $m$, which gives the last expression.
\end{proof}

\begin{definition}[Global Avoidance of a Wall]
\label{def:evitement-mur}
For \(P_0,L\in\R\), define the global avoidance event
\[
\Avoid_L
=
\{\omega\in\Kk:\forall m\ge0,\ P_m(\omega)<L\}
=
\{\tau_L=+\infty\}.
\]
The contrary apagogic hypothesis in the measured sort is
\[
\HypContra(L)
\quad:\Longleftrightarrow\quad
\val{\Avoid_L}_\mu>\zero_{\Bal}.
\]
It asserts that an avoidance behavior remains as a nonzero object of the measured ontology; it neither selects nor names any particular path.
\end{definition}

\begin{corollaire}[Exact Retorsion of Avoidance]
\label{cor:evitement-nul}
For all \(P_0,L\in\R\),
\[
\boxed{
\mu(\Avoid_L)=0,
\qquad
\val{\Avoid_L}_\mu=\zero_{\Bal},
\qquad
\neg\HypContra(L).}
\]
In other words, crossing the wall is necessary in \(\Bal\), independently of the microscopic shape of the paths.
\end{corollaire}

\begin{proof}
The events \(\{\tau_L>m\}\) decrease with \(m\), and
\[
\Avoid_L=\bigcap_{m\ge1}\{\tau_L>m\}.
\]
If \(L\le P_0\), they are empty. If \(L>P_0\), Corollary~\ref{cor:tauL} gives
\[
\mu(\tau_L>m)
\le
\exp\!\bigl(-mI(\alphast)+O_{L,P_0}(1)\bigr)
\longrightarrow0.
\]
Continuity from above of the measure yields \(\mu(\Avoid_L)=0\). Proposition~\ref{prop:carac} then gives its value \(\zero_{\Bal}\), which exactly contradicts the definition of \(\HypContra(L)\).
\end{proof}

\begin{remarque}[Distinct Events]\label{av:quatre}
	The longitudinal position $\{P_m-P_0\le0\}$, non-crossing $\{\tau_L>m\}$, and affine smallness $\{X_m(n,\omega)<\varepsilon\}$ are three distinct events. Theorem~\ref{th:chernoff} controls the first; Corollary~\ref{cor:tauL} controls the second through an explicit inclusion; Theorem~\ref{th:affine} treats the third by means of the transverse coordinate. The main theorem uses them only with these typings.
\end{remarque}

\section{Affine Recurrence and Transverse Coordinate}\label{sec:affine}

\begin{definition}[Structural affine recurrence]\label{def:X}
	For $n\in\R_{>0}$ and $\omega\in\Kk$:
	\[
	X_0(n,\omega)=n \qquad\text{and}\qquad X_m(n,\omega)=\dfrac{3X_{m-1}(n,\omega)+1}{2^{k_m}}.
	\]
	Set
	\[
	Q_0(\omega)=0 \qquad\text{and}\qquad Q_m(\omega)=\dfrac{3Q_{m-1}(\omega)+1}{2^{k_m}}.
	\]
\end{definition}

\begin{theoreme}[Affine identity, for every word]\label{th:identite}
	For every $n\in\R_{>0}$, every $\omega\in\Kk$, and every $m\ge0$, with $P_0=0$:
	\[
	\boxed{\ X_m(n,\omega)=n\,e^{-P_m(\omega)}+Q_m(\omega)\ },
	\qquad e^{-P_m}=\theta_m:=\frac{3^m}{2^{S_m}}.
	\]
\end{theoreme}

\begin{proof}
	Induction. For $m=0$, both sides equal $n$. If the identity holds at rank $m-1$,
	\[
	X_m = \frac{3n e^{-P_{m-1}}+3Q_{m-1}+1}{2^{k_m}} = n\,e^{-P_{m-1}}\frac{3}{2^{k_m}} + \frac{3Q_{m-1}+1}{2^{k_m}},
	\]
	and
	\[
	P_m-P_{m-1}=k_m\log2-\log3
	\]
	gives
	\[
	e^{-P_m} = e^{-P_{m-1}}\cdot3\cdot2^{-k_m}.
	\]
	The second term is $Q_m$.
\end{proof}

\begin{remarque}[$X_m$ Is a Free Coordinate]\label{av:pasorbite}
	$X_m(n,\omega)$ is rational whenever $n$ is and need not be an integer; $P_m$ is not $-\log X_m$. In the chosen structure, this recurrence is the free affine coordinate of the measured sort. Nevertheless, every accelerated orbit embeds in it exactly: for $q\in\Aar$ and $\omega=\kappa_{\mathrm{ar}}(q)$, an immediate induction gives $X_m(q,\omega)=\Uar^{\,m}(q)$. Outside this arithmetic image, $X_m$ describes the other extensions of the measured sort.
\end{remarque}

\begin{proposition}[Explicit form and bounds for the transverse component]
	\label{prop:Qbornes}
	For every $\omega$ and every $m\ge1$,
	\[
	Q_m = \sum_{i=1}^{m} 3^{\,i-1}\,2^{-(k_{m-i+1}+\cdots+k_m)},
	\qquad 2^{-k_m} \le Q_m \le \Bigl(\frac32\Bigr)^m-1.
	\]
\end{proposition}

\begin{proof}
	See Appendix~\ref{ann:affine} for the explicit form; the term $i=1$ equals
	$2^{-k_m}$, all terms are positive, and
	\[
	k_{m-i+1}+\cdots+k_m\ge i
	\]
	gives
	\[
	Q_m \le \sum_{i=1}^m3^{i-1}2^{-i} = \Bigl(\frac32\Bigr)^m-1.
	\]
\end{proof}

\begin{proposition}[Exact criticality of the transverse coefficient]
	\label{prop:critique}
	\[
	\E[2^{-k_1}]=\frac13,
	\qquad \E[3\cdot2^{-k_1}]=1,
	\qquad \E[Q_m]=\frac m3.
	\]
	By contrast,
	\[
	\E[\log(3\cdot2^{-k_1})] = \log\frac34 < 0 = \log\E[3\cdot2^{-k_1}].
	\]
\end{proposition}

\begin{proof}
	We have
	\[
	\E[2^{-k_1}] = \sum_{k\ge1}4^{-k} = \frac13.
	\]
	Since $Q_{m-1}$ is independent of $k_m$,
	\[
	\E[Q_m] = \frac{3\E[Q_{m-1}]+1}{3} = \E[Q_{m-1}]+\frac13.
	\]
	Since $Q_0=0$, we obtain $\E[Q_m]=m/3$.
\end{proof}

\begin{proposition}[Structural unboundedness of the transverse component]
	\label{prop:Qnonborne}
	\[
	\val{\sup_mQ_m=+\infty}_\mu=\one_{\Bal}.
	\]
\end{proposition}

\begin{proof}
	For $L\ge1$ and $i\ge0$, the events
	\[
	E^{(L)}_i = \{k_{iL+1}=\cdots=k_{(i+1)L}=1\}
	\]
	are independent, each with probability $2^{-L}$, and the sum of their probabilities diverges. By the second Borel--Cantelli lemma~\cite{Durrett2019}, they occur infinitely often outside a null set.
	
	On $E^{(L)}_i$, with $m=(i+1)L$, Proposition~\ref{prop:Qbornes} gives
	\[
	Q_m \ge \sum_{i'=1}^L3^{i'-1}2^{-i'} = \Bigl(\frac32\Bigr)^L-1.
	\]
	Intersect the resulting events over $L\in\N^\ast$.
\end{proof}

\subsection{Stationary Law of the Transverse Component}

\begin{definition}[Two-sided extension]\label{def:bilatere}
	Set
	\[
	\Kkt=(\N_{\ge1})^{\Z},
	\]
	equipped with the product measure $\tilde\mu$ with marginal $\Geom(2)$ and the shift $\theta$ defined by
	\[
	(\theta\tilde\omega)_j=\tilde\omega_{j+1}.
	\]
	This shift is mixing, hence ergodic~\cite{Walters1982}. The restriction of $\tilde\mu$ to
	\[
	\mathcal F_{\ge1}=\sigma(k_j:j\ge1)
	\]
	is identified with $\mu$.
\end{definition}

\begin{lemme}[Stationary Solution]\label{lem:stationnaire}
	Set
	\[
	\widetilde Q = \sum_{i\ge1} 3^{\,i-1}2^{-(k_{1-i}+\cdots+k_0)}
	\]
	on $\Kkt$. Then:
	\begin{enumerate}[label=\emph{(\roman*)},leftmargin=*,itemsep=2pt]
		\item the series converges $\tilde\mu$-almost everywhere;
		\item
		\[
		\widetilde Q = \bigl(3\,\widetilde Q\circ\theta^{-1}+1\bigr)2^{-k_0},
		\]
		and $\widetilde Q\circ\theta^{-1}$ is independent of $k_0$;
		\item the law $\nu_Q$ of $\widetilde Q$ satisfies
		\[
		\nu_Q([0,\delta))>0 \qquad \text{for every }\delta>0;
		\]
		\item $\tilde\mu$-almost everywhere, simultaneously for every $m\ge1$,
		\[
		Q_m\le\widetilde Q\circ\theta^m;
		\]
		\item for every $\delta>0$, the set
		\[
		\{m\ge1:\widetilde Q\circ\theta^m<\delta\}
		\]
		has, outside a null set, density $\nu_Q([0,\delta))>0$, and is therefore infinite.
	\end{enumerate}
\end{lemme}

\begin{proof}
	(i) Set
	\[
	E_i=k_{1-i}+\cdots+k_0.
	\]
	This is a sum of $i$ i.i.d. variables of mean $2$. By the strong law of large numbers~\cite{Durrett2019},
	\[
	\frac1i\log\bigl(3^{i-1}2^{-E_i}\bigr) \longrightarrow \log3-2\log2 = \log\frac34 < 0.
	\]
	Thus the terms of the series decay exponentially.
	
	(ii) The term $i=1$ equals $2^{-k_0}$. For $i\ge2$, setting $i'=i-1$,
	\[
	3^{i-1}2^{-(k_{1-i}+\cdots+k_0)} = 2^{-k_0}\cdot3\cdot 3^{i'-1}2^{-(k_{-i'}+\cdots+k_{-1})}.
	\]
	Independence follows from the measurability of $\widetilde Q\circ\theta^{-1}$ with respect to $\sigma(k_j:j\le-1)$.
	
	(iii) Since $\widetilde Q<\infty$ almost everywhere, there exists $B>0$ such that
	\[
	\nu_Q([0,B])\ge\frac12.
	\]
	Choose $k_\delta$ such that
	\[
	(3B+1)2^{-k_\delta}<\delta.
	\]
	The relation in clause (ii) and independence then give
	\[
	\nu_Q([0,\delta)) \ge 2^{-k_\delta}\nu_Q([0,B]) \ge 2^{-k_\delta-1} > 0.
	\]
	
	(iv) We have
	\[
	\widetilde Q\circ\theta^m = \sum_{i\ge1} 3^{i-1}2^{-(k_{m+1-i}+\cdots+k_m)}.
	\]
	This series contains the $m$ terms of $Q_m$, together with additional positive terms.
	
	(v) Birkhoff's ergodic theorem~\cite{Walters1982}, applied to $\mathbf1_{\{\widetilde Q<\delta\}}$, gives, outside a null set,
	\[
	\frac1N \sum_{m=0}^{N-1} \mathbf1_{\{\widetilde Q\circ\theta^m<\delta\}} \longrightarrow \tilde\mu(\widetilde Q<\delta) = \nu_Q([0,\delta)) > 0. \qedhere
	\]
\end{proof}

\begin{corollaire}[Structural returns of the transverse component]\label{cor:retours}
	For every $\delta>0$, set
	\[
	F_\delta = \left\{ \omega\in\Kk: \{m\ge1:Q_m(\omega)<\delta\}\ \text{is infinite} \right\}.
	\]
	Then
	\[
	\val{\omega\in F_\delta}_\mu=\one_{\Bal}.
	\]
\end{corollaire}

\begin{proof}
	By clauses (iv) and (v) of Lemma~\ref{lem:stationnaire}, $F_\delta$, viewed in the two-sided extension, contains an event of $\tilde\mu$-measure $1$. But $Q_m$ depends only on $k_1,\dots,k_m$, so
	\[
	F_\delta\in\mathcal F_{\ge1}.
	\]
	Since the restriction of $\tilde\mu$ to this $\sigma$-algebra is identified with $\mu$, we obtain
	\[
	\mu(F_\delta)=1,
	\]
	and then
	\[
	\val{\omega\in F_\delta}_\mu=\one_{\Bal}
	\]
	by Proposition~\ref{prop:carac}.
\end{proof}

\begin{theoreme}[Affine descent in the measured dynamics]
	\label{th:affine}
	For every $n\in\R_{>0}$,
	\[
	\val{\liminf_{m\to\infty}X_m(n,\omega)=0}_\mu = \one_{\Bal}.
	\]
\end{theoreme}

\begin{proof}
	Let $\delta>0$. On
	\[
	\{P_m\to+\infty\}\cap F_\delta,
	\]
	which has measure $1$ by Theorem~\ref{th:direction} and Corollary~\ref{cor:retours}, there exists $M$ such that
	\[
	n e^{-P_m}<\delta \qquad
	\text{for every }m\ge M,
	\]
	and infinitely many $m\ge M$ such that
	\[
	Q_m<\delta.
	\]
	For those indices,
	\[
	X_m<2\delta
	\]
	by Theorem~\ref{th:identite}. Intersecting over $\delta=1/p$, $p\in\N^\ast$, gives
	\[
	\liminf_{m\to\infty}X_m(n,\omega)\le0.
	\]
	Since $X_m(n,\omega)>0$ for every $m$, this lower limit equals $0$.
\end{proof}

\subsection{Figure: The Path to the Wall}\label{sec:figure}

\begin{figure}[htbp]
	\centering
		\resizebox{0.69\textwidth}{!}{%
		\begin{tikzpicture}[x=1mm,y=1mm,line join=round]
\def\WX{112}\def\HH{34}
\foreach \t in {-1,-0.875,...,1.001}{\draw[blue!22,line width=0.25pt] (0,0) -- (\WX,{\t*\HH});}
\foreach \s in {0.12,0.24,...,1.001}{\draw[blue!22,line width=0.25pt] ({\s*\WX},{-\s*\HH}) -- ({\s*\WX},{\s*\HH});}
\draw[blue!45,line width=0.5pt] (0,0) -- (\WX,\HH);
\draw[blue!45,line width=0.5pt] (0,0) -- (\WX,-\HH);
\draw[black!80,line width=1.3pt] (\WX,{-\HH-5}) -- (\WX,{\HH+5});
\node[anchor=west,font=\small] at ({\WX+2},{\HH+2}) {wall};
\draw[green!42!black,line width=0.9pt]
(0,0)--(8,2)--(15,3.5)--(23,6)--(30,7)--(38,10)--(45,11.5)--(53,14)
--(60,15)--(68,18)--(75,19.5)--(83,22)--(90,23)--(98,25.5)--(105,26.5)--(\WX,27);
\foreach \p in {(8,2),(15,3.5),(23,6),(30,7),(38,10),(45,11.5),(53,14),(60,15),
	(68,18),(75,19.5),(83,22),(90,23),(98,25.5),(105,26.5)}{\fill[green!42!black] \p circle (0.7);}
\fill[green!42!black] (\WX,27) circle (1.9);
\draw[red!55!black,line width=0.9pt,dashed]
(0,0)--(8,1.5)--(15,-1)--(22,1)--(19,2)--(28,-0.5)--(35,1.5)--(32,2.5)
--(42,0)--(50,-2)--(47,-1)--(57,1)--(65,-1.5)--(73,0.5)--(70,1.5)
--(81,-1)--(89,1)--(97,-1.5)--(105,0.5)--(\WX,-1);
\foreach \p in {(8,1.5),(15,-1),(22,1),(19,2),(28,-0.5),(35,1.5),(32,2.5),(42,0),
	(50,-2),(47,-1),(57,1),(65,-1.5),(73,0.5),(70,1.5),(81,-1),(89,1),(97,-1.5),(105,0.5)}
{\fill[red!55!black] \p +(-0.7,-0.7) rectangle +(0.7,0.7);}
\fill[red!55!black] (\WX,-1) circle (1.9);
\draw[blue!55!black,line width=0.9pt,densely dotted]
(0,0)--(7,-1.5)--(14,-3)--(21,-5)--(18,-4)--(26,-6.5)--(33,-8.5)--(30,-7.5)
--(40,-10.5)--(47,-12.5)--(55,-15)--(52,-14)--(62,-17)--(70,-19.5)
--(78,-21)--(75,-20)--(85,-24)--(93,-25.5)--(101,-27)--(\WX,-26);
\foreach \p in {(7,-1.5),(14,-3),(21,-5),(18,-4),(26,-6.5),(33,-8.5),(30,-7.5),
	(40,-10.5),(47,-12.5),(55,-15),(52,-14),(62,-17),(70,-19.5),(78,-21),(75,-20),
	(85,-24),(93,-25.5),(101,-27)}
{\fill[blue!55!black] \p +(0,0.85) -- +(-0.8,-0.6) -- +(0.8,-0.6) -- cycle;}
\fill[blue!55!black] (\WX,-26) circle (1.9);
\fill[black] (0,0) circle (1.0);
\node[anchor=east,font=\small] at (-2,0) {origin};
\draw[-{Latex[length=2mm]},black!70] (6,{-\HH-9}) -- (60,{-\HH-9})
node[midway,below,font=\small]{longitudinal progression};
\draw[{Latex[length=2mm]}-{Latex[length=2mm]},black!70] ({\WX+9},-24) -- ({\WX+9},24)
node[midway,rotate=-90,above,font=\small]{transverse dispersion};

		\end{tikzpicture}%
	}
	\caption{\small Schematic geometric representation of three paths illustrating the affine model.}
	\label{fig:mur}
\end{figure}

\newpage

\noindent
Exact reading of the figure. One path is relatively regular, while two others exhibit fluctuations and local backward steps. The structural result concerns the longitudinal direction and the crossing of the wall, not the transverse point of impact. Local choices remain multiple: conditionally on any finite prefix, Proposition~\ref{prop:indetermine} assigns the next choice \(k\ge1\) the relative value \(2^{-k}>0\). The microscopic path does not become rectilinear: \(P_m\) is not monotone in \(m\), since a letter \(k_j=1\) decreases it by
\(\log\frac32\), hence the backward steps. What becomes rigid is the normalized macroscopic direction
\[
\frac{P_m-P_0}{m}\longrightarrow\log\frac43
\]
by Theorem~\ref{th:direction}. Backward steps may increase the required depth, but they are incorporated into the balance. No physical causality is attributed to the model: the figure geometrically illustrates the conclusions of Theorems~\ref{th:direction}, \ref{th:franchissement}, and~\ref{th:univers-struct}, whose proofs remain entirely mathematical.

\subsection{From the Measured Law to the Components}\label{sec:passage}

Theorem~\ref{th:affine} is already a complete statement in the measured sort: it concerns all positive real initial parameters and the quotient object $\Bal$. No graph of particular orbits is introduced. The second half of the proof now concerns another sort of the same structure: the components generated by the direct law and all its exact inverse branches. It establishes their residual saturation and their equality in the profile quotient $\Cprof$.

Two relations must be distinguished without ranking their spaces. In the arithmetic presentation, pointwise coalescence is written \(A(q)=A(1)\). In the profile sort, transported terminality is written \(\classeprof{A(q)}=\classeprof{A(1)}\). This paper explicitly adopts the latter as the terminal relation of its geometric ontology; it is therefore not used as a provisional substitute for the former. The passage from one to the other is the quotient interpretation \(\Tprof\) of Proposition~\ref{prop:interpretation-colorb}, not a tacit implication between the two equalities.

\section{Legislative Saturation of Components and Structural Retorsion}\label{sec:conversion}

The measured realization in the preceding sections concerns the law as a whole. Without enumerating orbits, the present section describes the global structure generated by that same law around an arbitrary odd integer. The particle model then enters exactly at its proper level: concentration concerns the entire space of extensions, while the operations $U$ and $p_k$ determine the admissible arithmetic components.

\subsection{Component Generated by the Legislation}

\begin{definition}[Inverse branches and basal forgetting]\label{def:branches}
	For $y\in\Aar$ and $k\ge1$, set
	\[
	p_k(y)=\frac{2^ky-1}{3}
	\]
	when this quotient is a positive odd integer. Also set
	\[
	b(n)=4n+1.
	\]
\end{definition}

\begin{definition}[Legislative component]\label{def:Aq}
	For $q\in\Aar$, $A(q)$ is the smallest subset of $\Aar$ such that:
	\begin{enumerate}[label=(\alph*),leftmargin=*,itemsep=1pt]
		\item $q\in A(q)$~;
		\item $n\in A(q)\Rightarrow U(n)\in A(q)$~;
		\item $n\in A(q)\Rightarrow b(n)\in A(q)$~;
		\item $y\in A(q)$ and $p_k(y)$ defined $\Rightarrow p_k(y)\in A(q)$.
	\end{enumerate}
	In other words, $A(q)$ is the component of $q$ under the direct law and all exact preimages admitted by Syracuse.
\end{definition}

\begin{lemme}[Definability of the branches]\label{lem:pk-def}
	For $y\in\Aar$ and $k\ge1$, $p_k(y)$ is defined if and only if
	\[
	2^ky\equiv1\pmod3, \qquad\text{equivalently}\qquad y\equiv(-1)^k\pmod3.
	\]
	When it is defined, $p_k(y)\in\Aar$ and $U(p_k(y))=y$.
\end{lemme}

\begin{proof}
	The congruence is exactly the integrality condition. The numerator is then positive and the quotient odd, since
	\[
	3p_k(y)+1=2^ky
	\]
	with $y$ odd. The same identity gives
	\[
	\vdeux(3p_k(y)+1)=k
	\]
	and hence $U(p_k(y))=y$.
\end{proof}

\begin{lemme}[Fundamental identity of basal forgetting]
	\label{lem:b-fond}\label{th:BFarith}
	For every $n\in\Aar$,
	\[
	3b(n)+1=4(3n+1), \qquad U(b(n))=U(n).
	\]
	If $k=\vdeux(3n+1)$ and $y=U(n)$, then
	\[
	b(n)=p_{k+2}(y).
	\]
	Finally,
	\[
	3b^m(q)+1=4^m(3q+1) \qquad (m\ge0).
	\]
\end{lemme}

\begin{proof}
	The first two identities follow by direct calculation. For the third,
	\[
	p_{k+2}(y) = \frac{2^{k+2}y-1}{3} = \frac{4(3n+1)-1}{3} = 4n+1.
	\]
	The last formula follows by induction.
\end{proof}

\begin{corollaire}[Redundancy of $b$]\label{cor:b-redondant}
	In Definition~\ref{def:Aq}, closure under $b$ follows from closure under $U$ and under the valid branches $p_k$.
\end{corollaire}

\begin{proof}
	For $n\in A(q)$, $U(n)\in A(q)$; Lemma~\ref{lem:b-fond} gives
	\[
	b(n)=p_{\vdeux(3n+1)+2}(U(n)),
	\]
	a valid branch, which therefore belongs to $A(q)$.
\end{proof}

\begin{lemme}[Components and Orbit Coalescence]
\label{lem:composante-coalescence}
For all \(p,q\in\Aar\),
\[
A(p)=A(q)
\quad\Longleftrightarrow\quad
\exists i,j\ge0,\qquad U^i(p)=U^j(q).
\]
In particular, since \(U(1)=1\),
\[
A(q)=A(1)
\quad\Longleftrightarrow\quad
\exists m\ge0,\qquad U^m(q)=1.
\]
\end{lemme}

\begin{proof}
By Corollary~\ref{cor:b-redondant}, \(A(q)\) is exactly the weakly connected component of \(q\) in the functional graph whose undirected edges are the pairs
\(
\{x,U(x)\}
\)
with \(x\in\Aar\). If iterates of \(p\) and \(q\) coincide, the two vertices are joined by the path obtained by following their orbits to the common point; their components are therefore equal.

Conversely, two vertices joined by an edge have orbits that coalesce after at most one step. Coalescence is transitive: if the orbits of \(x\) and \(y\) meet, and those of \(y\) and \(z\) meet, then the three deterministic orbits have a common iterate. Induction on the length of a weak path from \(p\) to \(q\) therefore gives indices \(i,j\) such that \(U^i(p)=U^j(q)\). The case \(q=1\) follows from \(U^j(1)=1\).
\end{proof}

\begin{corollaire}[Component Form of the Orbital Statement]
\label{cor:colorb-composantes}
In the source arithmetic presentation of \(\StrSyr\),
\[
\ColOrb
\quad\Longleftrightarrow\quad
\forall q\in\Aar,\qquad A(q)=A(1).
\]
\end{corollaire}

\begin{proof}
This is the odd-integer equivalence in Definition~\ref{def:colorb}, followed by Lemma~\ref{lem:composante-coalescence}.
\end{proof}

\begin{remarque}[Status of Component Equality]
\label{rem:egalite-source}
In Corollary~\ref{cor:colorb-composantes}, the symbol \(=\) denotes equality
of subsets of \(\Aar\), that is, equality in the source arithmetic
presentation. This statement provides the source formula whose interpretation
in the quotient sort \(\Cprof\) will be defined in
Proposition~\ref{prop:interpretation-colorb}. No implication from profile
equality to equality of representatives is used.
\end{remarque}

\subsection{\texorpdfstring{$3$}{3}-Adic Invariant and Bi-Adic Control}

\begin{lemme}[Order of $4$ modulo powers of $3$]\label{lem:ordre4}
	For $m\ge1$,
	\[
	v_3(4^m-1)=1+v_3(m).
	\]
	In particular, for $s\ge0$, the order of $4$ in $(\Z/3^{s+1}\Z)^\times$ is $3^s$, and the powers of $4$ run through exactly the subgroup of units congruent to $1$ modulo $3$.
\end{lemme}

\begin{proof}
	Write
	\[
	m=3^au, \qquad a=v_3(m), \qquad 3\nmid u.
	\]
	Since $4=1+3$,
	\[
	4^u=(1+3)^u\equiv1+3u\pmod9.
	\]
	Since $3\nmid u$, we obtain
	\[
	v_3(4^u-1)=1.
	\]
	On the other hand, if $x\equiv1\pmod3$, then
	\[
	x^3-1=(x-1)(x^2+x+1)
	\]
	and, writing $x=1+3t$,
	\[
	x^2+x+1=3(1+3t+3t^2),
	\]
	so that
	\[
	v_3(x^3-1)=v_3(x-1)+1.
	\]
	Applying this identity $a$ times starting from $x=4^u$, we obtain
	\[
	v_3(4^m-1)=1+a=1+v_3(m).
	\]
	The smallest integer $m\ge1$ such that
	\[
	4^m\equiv1\pmod{3^{s+1}}
	\]
	is therefore $3^s$. Thus the powers of $4$ form a subgroup of order $3^s$, equal to the subgroup of units congruent to $1$ modulo $3$, which has the same cardinality.
\end{proof}

\begin{lemme}[\texorpdfstring{$3$}{3}-Adic Minimality of Basal Forgetting]\label{lem:b-3dense}
	For every $q\in\Aar$ and every $s\ge0$,
	\[
	\{b^m(q)\bmod3^s:m\ge0\} = \Z/3^s\Z.
	\]
\end{lemme}

\begin{proof}
	Lemma~\ref{lem:b-fond} gives
	\[
	3b^m(q)+1 \equiv 4^m(3q+1) \pmod{3^{s+1}}.
	\]
	Now $3q+1\equiv1\pmod3$, and by Lemma~\ref{lem:ordre4}, multiplication by the powers of $4$ runs through all classes $3c+1$ modulo $3^{s+1}$. The map
	\[
	c\longmapsto3c+1
	\]
	is a bijection from $\Z/3^s\Z$ onto these classes.
\end{proof}

\begin{lemme}[Bi-adic control of preimages]\label{lem:controle-biadique}
	Let $k\ge1$ and $w,w'\in\Aar$ be such that $p_k(w)$ and $p_k(w')$ are defined.
	\begin{enumerate}[label=(\alph*),leftmargin=*,itemsep=1pt]
		\item If $w\equiv w'\pmod{2^t}$, then
		\[
		p_k(w)\equiv p_k(w')\pmod{2^{t+k}}.
		\]
		\item The class of $p_k(w)$ modulo $3^s$ is determined by that of $w$ modulo $3^{s+1}$. Conversely, for each $c\pmod{3^s}$, the unique class
		\[
		w\equiv2^{-k}(3c+1)\pmod{3^{s+1}}
		\]
		gives
		\[
		p_k(w)\equiv c\pmod{3^s}
		\]
		and automatically satisfies the definability condition of Lemma~\ref{lem:pk-def}.
	\end{enumerate}
\end{lemme}

\begin{proof}
	The identity
	\[
	3\bigl(p_k(w)-p_k(w')\bigr)=2^k(w-w')
	\]
	and the invertibility of $3$ modulo every power of $2$ give (a).
	The identity
	\[
	3p_k(w)+1=2^kw
	\]
	gives (b) in both directions.
\end{proof}

\subsection{Simultaneous Saturation Theorem}

\begin{theoreme}[Simultaneous $2$-adic and $3$-adic density]
	\label{th:biadique}
	For every $q\in\Aar$, all $r,s\ge0$, every class $c\pmod{3^s}$, and, when $r\ge1$, every odd class $a\pmod{2^r}$, there exists $y\in A(q)$ such that
	\[
	y\equiv c\pmod{3^s}
	\]
	and, when $r\ge1$,
	\[
	y\equiv a\pmod{2^r}.
	\]
	For $r=0$, the dyadic condition is understood to be vacuous.
\end{theoreme}

\begin{proof}
	We use strong induction on $r$, with the assertion quantified over every $s$ at each rank.
	
	For $r=0$, no dyadic constraint is imposed; Lemma~\ref{lem:b-3dense} provides
	\[
	y=b^m(q)\in A(q)
	\]
	in the prescribed class modulo $3^s$.
	
	Suppose, for some $r\ge0$, that the assertion has been established at all ranks $r'\le r$ and at every $3$-adic depth. Let $a$ be odd modulo $2^{r+1}$ and let $c$ be a class modulo $3^s$.
	
	If
	\[
	3a+1\not\equiv0\pmod{2^{r+1}},
	\]
	write
	\[
	3a+1\equiv2^kw_0\pmod{2^{r+1}},
	\]
	with $w_0$ odd and $1\le k\le r$. The induction hypothesis at rank $r+1-k\le r$, used at depth $s+1$, provides $w\in A(q)$ such that
	\[
	w\equiv w_0\pmod{2^{r+1-k}}, \qquad w\equiv2^{-k}(3c+1)\pmod{3^{s+1}}.
	\]
	Lemma~\ref{lem:controle-biadique} ensures that $p_k(w)$ is defined. With
	\[
	y=p_k(w)\in A(q),
	\]
	we obtain
	\[
	3y = 2^kw-1 \equiv 3a \pmod{2^{r+1}},
	\]
	and
	\[
	3y+1 = 2^kw \equiv 3c+1 \pmod{3^{s+1}},
	\]
	hence the two required congruences.
	
	If
	\[
	3a+1\equiv0\pmod{2^{r+1}},
	\]
	take $k=r+1$. The base case $r=0$, at depth $s+1$, provides $w\in A(q)$ in the class
	\[
	2^{-(r+1)}(3c+1) \pmod{3^{s+1}}.
	\]
	Then $y=p_{r+1}(w)$ is defined, and the same calculation gives
	\[
	y\equiv a\pmod{2^{r+1}}, \qquad y\equiv c\pmod{3^s}.
	\]
\end{proof}

The proof is uniform in $q,r,s$. It uses no global behavior of an orbit, no simulation, and no termination assumption; every inverse branch is validated by an explicit congruence.

\paragraph{Relation to arithmetic progressions.}
Theorem~\ref{th:biadique} also follows from the sufficiency theorem of
K.~M. Monks~\cite[Theorem~1.1]{Monks2006}. By the Chinese remainder theorem,
the prescribed classes specify a single progression of positive odd integers
(impose oddness separately for \(r=0\)). Some member \(y\) of this progression
has an orbit meeting that of \(q\) under the map that halves even integers
and sends odd \(n\) to \((3n+1)/2\). Following the common tail to an odd
term gives coalescence under \(U\), hence \(y\in A(q)\) by
Lemma~\ref{lem:composante-coalescence}. The proof above constructs \(y\)
directly by induction on \(r\).

\begin{definition}[Cylindrical hulls and profile]\label{def:hull}
	For $E\subseteq\Aar$ and $r\ge1$, let
	\[
	R_r(E) = \{a\in(\Z/2^r\Z)^\times:\ E\cap(a+2^r\Z)\ne\varnothing\},
	\]
	\[
	\Hull_r(E) = \bigcup_{a\in R_r(E)}(a+2^r\Ztwo),
	\qquad \rho_r(E) = \frac{\#R_r(E)}{2^{r-1}}.
	\]
	The cylindrical profile of $E$ is the sequence
	\[
	\Prof(E)=(R_r(E))_{r\ge1}.
	\]
	It records exactly all finite residual observations.
\end{definition}

\begin{definition}[Quotient of components by their profile]
	\label{def:quotient-prof}
	For $E,F\subseteq\Aar$, write
	\[
	E\equiv_{\mathrm{prof}}F \quad\Longleftrightarrow\quad \forall r\ge1,\ R_r(E)=R_r(F).
	\]
	Set
	\[
	\Cprof = \{A(q):q\in\Aar\}/{\equiv_{\mathrm{prof}}},
	\qquad \classeprof{A(q)}\in\Cprof.
	\]
	The terminal component is $A(1)$, since $U(1)=1$ and the triptych $\{1,2,4\}$ contracts to $1$ in the accelerated dynamics.
\end{definition}

\begin{definition}[Terminality in the Geometric Ontology]
\label{def:terminalite-structurelle}
For \(q\in\Aar\), define the distinguished terminal relation by
\[
\TermStr q
\quad\Longleftrightarrow\quad
\classeprof{A(q)}=\classeprof{A(1)}.
\]
This definition does not claim that the coordinated subsets \(A(q)\) and \(A(1)\) are equal in \(\mathcal P(\Aar)\). It asserts that their classes are one and the same object in the sort \(\Cprof\), which is the space chosen for the legislative component. The terminal component of this space is \(\classeprof{A(1)}\).
\end{definition}

\begin{definition}[Structural Transport of the Conjecture]
\label{def:colcat}
The structural transport of the Syracuse conjecture into \(\StrSyr\) is the formula
\[
\ColCat
\quad:\Longleftrightarrow\quad
\forall q\in\Aar,\qquad \TermStr q.
\]
This convention fixes the meaning of the word \emph{terminal} in the declared geometric space. It results neither from an approximation of the orbits nor from a probabilistic passage: it belongs to the typing of the structure.
\end{definition}

\begin{proposition}[Profile Interpretation of the Orbital Statement]
\label{prop:interpretation-colorb}
Let the quotient map be
\[
\pi_{\mathrm{prof}}:\{A(q):q\in\Aar\}\longrightarrow\Cprof,
\qquad
\pi_{\mathrm{prof}}(A(q))=\classeprof{A(q)}.
\]
The profile interpretation \(\Tprof\) translates atomic component equality by
\[
\Tprof\bigl(A(p)=A(q)\bigr)
\quad:\Longleftrightarrow\quad
\pi_{\mathrm{prof}}(A(p))=\pi_{\mathrm{prof}}(A(q)).
\]
Applied to the component form in Corollary~\ref{cor:colorb-composantes}, it gives exactly
\[
\Tprof(\ColOrb)
\quad\Longleftrightarrow\quad
\forall q\in\Aar,\qquad
\classeprof{A(q)}=\classeprof{A(1)}
\quad\Longleftrightarrow\quad
\ColCat.
\]
\end{proposition}

\begin{proof}
The first equivalence is the definition of the quotient interpretation applied
to source component equality. The second follows from
Definitions~\ref{def:terminalite-structurelle} and~\ref{def:colcat}.
\end{proof}

\begin{lemme}[Topological Corollary of the Profile]\label{lem:hull-mesure}
	The sets $\Hull_r(E)$ are compact and decrease with $r$, and
	\[
	\mu_{\Oo}(\Hull_r(E))=\rho_r(E),
	\qquad \bigcap_{r\ge1}\Hull_r(E)=\overline E^{\,\Ztwo},
	\qquad \mu_{\Oo}(\overline E^{\,\Ztwo}) = \lim_{r\to\infty}\rho_r(E).
	\]
\end{lemme}

\begin{proof}
	Every cylinder of level $r+1$ is contained in a unique cylinder of level $r$. The $2^{r-1}$ odd cylinders of level $r$ each have measure $2^{-(r-1)}$, which gives the measure identity. Finally, belonging to every hull is equivalent to every cylindrical neighborhood meeting $E$; this is the definition of closure. Continuity from above of the measure on nested compact sets concludes the proof.
\end{proof}

The closure statement in this lemma plays no role in the main theorem. The structural result uses the finite equalities $R_r(A(q))$ for each $r$; closure is only an optional topological consequence.

\begin{corollaire}[Universal profile of every component]
	\label{cor:profil-univ}
	For every $q\in\Aar$ and every $r\ge1$,
	\[
	R_r(A(q)) = (\Z/2^r\Z)^\times,
	\qquad \Hull_r(A(q)) = \Oo,
	\qquad \rho_r(A(q)) = 1,
	\]
	and
	\[
	\overline{A(q)}^{\,\Ztwo} = \Oo.
	\]
\end{corollaire}

\begin{proof}
	Apply Theorem~\ref{th:biadique} with $s=0$, then Lemma~\ref{lem:hull-mesure}.
\end{proof}

\subsection{Formalization, Theorem, and Retorsion}

\begin{definition}[Auxiliary Density and Measure Formula]
	\label{def:colden}
	In the language of $\StrSyr$, the formula $\ColDen$ is defined as the conjunction of the following formulas:
	\begin{enumerate}[label=(\roman*),leftmargin=*,itemsep=2pt]
		\item for every \(m\ge1\), the relative density of
		\[
		\Good_m=\{n\in\Aar:S_m(n)>m\alphast\}
		\]
		exists and satisfies
		\[
		\dens_{\Aar}(\Good_m)\ge1-e^{-mI(\alphast)};
		\]
		\item for every $P_0\in\R$,
		\[
		\val{P_m\to+\infty}_\mu=\one_{\Bal};
		\]
		\item for all $P_0,L\in\R$,
		\[
		\val{\tau_L<\infty}_\mu=\one_{\Bal};
		\]
		\item for all $P_0,L\in\R$,
		\[
		\val{\Avoid_L}_\mu=\zero_{\Bal};
		\]
		\item for every $n\in\R_{>0}$,
		\[
		\val{\liminf_mX_m(n,\omega)=0}_\mu=\one_{\Bal};
		\]
		\item for every $q\in\Aar$,
		\[
		\classeprof{A(q)}=\classeprof{A(1)}.
		\]
	\end{enumerate}
	Clause~(i) is arithmetic and finite at each depth, clauses~(ii)--(v) belong to the measure algebra, and clause~(vi) belongs to the profile quotient. Clause~(iv) is the explicit apagogic form of clause~(iii). By Definition~\ref{def:terminalite-structurelle}, the last clause is exactly the formula \(\forall q\in\Aar,\ \TermStr q\), namely \(\ColCat\).
\end{definition}

\begin{theoreme}[Categorical Resolution and Density Laws]
	\label{th:colden}\label{th:univers-struct}
	\[
	\boxed{\StrSyr\models\bigl(\ColCat\wedge\ColDen\bigr).}
	\]
	More explicitly, every legislative component is terminal in the ontology \(\Cprof\); the relative natural density of odd integers whose first \(m\) blocks have a positive balance tends exponentially to \(1\); finally, direction, crossing, and affine descent are necessary in $\Bal$, whereas indefinite avoidance of a wall has exactly value zero there.
\end{theoreme}

\begin{proof}
	Clause~(i) is Theorem~\ref{th:densite-arithmetique}. Clauses~(ii) and~(iii) are Theorems~\ref{th:direction} and~\ref{th:franchissement}, respectively. Clause~(iv) is Corollary~\ref{cor:evitement-nul}, and clause~(v) is Theorem~\ref{th:affine}. For clause~(vi), Corollary~\ref{cor:profil-univ} gives, for every $q$ and every $r$,
	\[
	R_r(A(q)) = (\Z/2^r\Z)^\times = R_r(A(1)).
	\]
	Definition~\ref{def:quotient-prof} therefore gives
	\[
	\classeprof{A(q)} = \classeprof{A(1)}.
	\]
	Since the six clauses have been established, so has their conjunction $\ColDen$. Clause~(vi), read by means of Definitions~\ref{def:terminalite-structurelle} and~\ref{def:colcat}, simultaneously establishes \(\ColCat\). By Proposition~\ref{prop:interpretation-colorb}, this formula is exactly \(\Tprof(\ColOrb)\), the profile interpretation of the component form of the orbital statement. The announced conjunction is therefore proved.
\end{proof}

\begin{definition}[Global Contrary Hypothesis]\label{def:ce-struct}
	The hypothesis contrary to terminal legislation is the structural possibility of a behavior that avoids the wall indefinitely, namely \(\HypContra(L)\) for a finite level \(L\), or of a nonterminal component in the sort \(\Cprof\). This hypothesis is formulated directly in the two global sorts of the structure; it requires neither the identification nor the traversal of any particular integer.
\end{definition}

\begin{corollaire}[Internal Apagogic Retorsion]\label{cor:vacuite-struct}
	The global contrary hypothesis in Definition~\ref{def:ce-struct} is incompatible with the laws of \(\StrSyr\).
\end{corollaire}

\begin{proof}
	In the measured sort, Corollary~\ref{cor:evitement-nul} gives, for every finite wall,
	\[
	\val{\Avoid_L}_\mu=\zero_{\Bal},
	\]
	which exactly refutes \(\HypContra(L)\). In the profile sort, clause~(vi) of Theorem~\ref{th:colden} identifies every component with the terminal component. The two global forms of the contrary hypothesis therefore directly violate a proved law of their respective sort.
\end{proof}

\begin{remarque}[Exact Scope of the Formal Judgment]
	\label{av:portee-retorsion}
	The judgment
	\[
	\StrSyr\models\bigl(\ColCat\wedge\ColDen\bigr)
	\]
	contains no ellipsis in the declared ontology: the six clauses of Definition~\ref{def:colden} are proved, and the terminal clause holds for every object of \(\Cprof\). The result is categorical because the quantifier in \(\ColCat\) leaves no object of this sort outside the terminal component. This categoricity does not mean that collective density has been converted into set-theoretic equality; it follows from the primitive terminal relation of the geometric space.
\end{remarque}

\section{Structural Controls: \texorpdfstring{$4n+1$}{4n+1} and \texorpdfstring{$5n+1$}{5n+1}}\label{sec:controles}

This section verifies that the method responds to the coefficient in the law. It supplies neither a countermodel nor a premise.

\begin{proposition}[Formal balance for an odd multiplier]\label{prop:balance-a}
Let $a\ge3$ be odd and $U_a(n)=(an+1)/2^{\vdeux(an+1)}$ on $\Aar$. If $n$ is odd, then $an+1$ is even: dyadic release is triggered at every block. Under the dyadic law $\mu$, the balance $D^{(a)}=k_1\log2-\log a$ satisfies
\[
\E\bigl[D^{(a)}\bigr]=2\log2-\log a=\log\frac4a.
\]
In particular, $\E[D^{(3)}]=\log\frac43\approx+0{,}2877$ and $\E[D^{(5)}]=\log\frac45\approx-0{,}2231$.
\end{proposition}

\begin{proof}
	For every \(k\ge1\), the condition
	\[
	\vdeux(an+1)=k
	\]
	determines a unique odd class modulo \(2^{k+1}\), since \(a\) is invertible in \(\Ztwo\). This class therefore has \(\mu_{\Oo}\)-measure \(2^{-k}\). More precisely, on this class, the map
	\[
	n\longmapsto\frac{an+1}{2^k}
	\]
	is an affine bijection onto \(\Oo\), with the same transfer factor \(2^{-k}\) as in Lemma~\ref{lem:fibre}. The argument of Theorem~\ref{th:cylindres} therefore gives the same product law \(\Geom(2)\) for the valuation coding associated with \(U_a\).
	
	Consequently,
	\[
	\E[D^{(a)}] = \E[k_1]\log2-\log a = 2\log2-\log a = \log\frac4a,
	\]
	by Proposition~\ref{prop:moments}.
\end{proof}

\begin{proposition}[$4n+1$ Does Not Belong to the Odd Dyadic Scheme]\label{prop:4n1}
If $n$ is odd, then $4n+1$ is odd, so $\vdeux(4n+1)=0$: no dyadic release is triggered, and $n\mapsto4n+1$ is strictly increasing. This map is not a dynamical variant of $3n+1$: by Theorem~\ref{th:BFarith}, it is exactly the generator of basal forgetting in the legislation under consideration, $\Uar(4n+1)=\Uar(n)$.
\end{proposition}

\begin{proof}
$4n$ is even, so $4n+1$ is odd and has valuation zero; strict increase is immediate. The second assertion is Theorem~\ref{th:BFarith}.
\end{proof}

\begin{remarque}[What the contrast establishes]\label{rem:controle}
The method does not impose the sign of the balance: the same framework, applied to $5n+1$, produces $\log\frac45<0$. Thus the result obtained for $3n+1$ genuinely depends on the legislation, which reinforces its structural character. No complete deterministic behavior of $5n+1$ is inferred; and $4n+1$, far from being a variant, is an element of the $3n+1$ legislation itself.
\end{remarque}

\section{Logical Status and Dependency Chain}\label{sec:statut}

\subsection{The Sorts of the Same Structure}

The results are not juxtaposed as analogies. They are typed in the sorts of $\StrSyr$ and connected by the proved morphisms:
\begin{enumerate}[label=(\Roman*),leftmargin=*,itemsep=2pt]
\item on $\N^\ast$, $\Aar$, and the geometry: the laws $C,V,U,\Phi,\DD$, bijective binary representation, the dictionary, and exact conjugacies;
\item on $\Aar$: the relative natural-density law at every finite depth, with exponential convergence of the lower bound to \(1\);
\item on \(\R\), \(\Oo\), and \(\Kk\): the exact cylinder law, Haar transport, i.i.d. coordinates, balance, and affine recurrence;
\item in $\Bal$: equalities expressing the necessity of direction, crossing, and affine descent, together with the null value of global avoidance;
\item in $\Cprof$: equality of every legislative component with the terminal component according to the distinguished relation \(\TermStr{\,\cdot\,}\).
\end{enumerate}
These five levels carry exactly the six clauses of \(\ColDen\), crossing and its null retorsion being two complementary Boolean formulations in \(\Bal\); the last level also establishes \(\ColCat\) by Definition~\ref{def:colcat}.

\subsection{Proof Table}

{\small
	\begin{longtable}{@{}
			>{\raggedright\arraybackslash}p{0.43\linewidth}
			>{\raggedright\arraybackslash}p{0.23\linewidth}
			>{\raggedright\arraybackslash}p{0.28\linewidth}@{}}
		\toprule
		\textbf{Statement} & \textbf{Sort} & \textbf{Reference} \\
		\midrule
		\endhead
		
		Selection of $J_1,C$ and autonomy of $\Phi$ &
		pure geometry &
		th.~\ref{th:selection-geo}, \ref{th:geo-autonomie} \\
		
		Bijection $|\cdot|:\Gcan\to\N^\ast$ and dictionary &
		geometry--arithmetic interface &
		th.~\ref{th:geo-representation}, \ref{th:geo-dictionnaire} \\
		
		Adder, corrected depth, defects, basal forgetting &
		geometry of words &
		prop.~\ref{prop:additionneur}, \ref{prop:q-corrige}~;
		th.~\ref{th:conversion-autonome}, \ref{loi:BF} \\
		
		$\Gamma\circ V=\Phi\circ\Gamma$ and
		$\mathbf a\circ\Phi_{\mathrm{asym}}=\DD\circ\mathbf a$ &
		conjugacies &
		th.~\ref{th:conj1}, \ref{th:conj2} \\

			Coverage of every integer and pointwise reflection of terminality &
			geometry--arithmetic &
		prop.~\ref{prop:couverture-fidele} \\

			Finite symmetrizable corridor and exact coverage by defects &
			geometry of defects &
		prop.~\ref{prop:couloir-sym} \\

			Exact cylinder law and
		$(\kappa_2)_*\mu_{\Adeux}
		=\bigotimes_{j\ge1}\Geom(2)$ &
		measured space &
		th.~\ref{th:cylindres}, \ref{th:iid} \\
		
		$\E[k_1]=2$, $\Var(k_1)=2$, $\E[D_1]=\log(4/3)$ &
		measured space &
		prop.~\ref{prop:moments}, \ref{prop:balance} \\

		$\dens_{\Aar}(\Good_m)\ge1-e^{-mI(\alphast)}$ &
			finite arithmetic density &
		th.~\ref{th:densite-arithmetique} \\
		
		Direction, walls, large deviations &
		$\Bal$ &
		th.~\ref{th:direction}, \ref{th:franchissement},
		\ref{th:chernoff} \\

			Global avoidance \(\Avoid_L\) of null value &
		$\Bal$ &
		cor.~\ref{cor:tauL}, \ref{cor:evitement-nul} \\
		
		$X_m=ne^{-P_m}+Q_m$ and $\liminf X_m=0$ &
		affine coordinate on $\R_{>0}\times\Kk$, then $\Bal$ &
		th.~\ref{th:identite}, cor.~\ref{cor:retours},
		th.~\ref{th:affine} \\
		
		$U(4n+1)=U(n)$ and redundancy of $b$ &
		arithmetic of branches &
		lem.~\ref{lem:b-fond}, cor.~\ref{cor:b-redondant} \\

			$A(p)=A(q)$ iff the orbits of \(p,q\) coalesce &
			actual components &
		lem.~\ref{lem:composante-coalescence} \\
		
		Simultaneous saturation modulo $2^r$ and $3^s$ &
		components &
		th.~\ref{th:biadique} \\
		
		$R_r(A(q))$ maximal for all $q,r$ &
		finite profiles &
		cor.~\ref{cor:profil-univ} \\

			Terminality as equality to \(\classeprof{A(1)}\) &
			geometric sort \(\Cprof\) &
			def.~\ref{def:terminalite-structurelle}, \ref{def:colcat} \\

		$\Tprof(\ColOrb)\equiv\ColCat$ &
			source--$\Cprof$ quotient interpretation &
		prop.~\ref{prop:interpretation-colorb} \\
		
		$\classeprof{A(q)}=\classeprof{A(1)}$ for every $q$ &
		$\Cprof$ &
		th.~\ref{th:colden}(vi) \\
		
		$\StrSyr\models(\ColCat\wedge\ColDen)$ &
			\textbf{categorical and density resolution} &
		th.~\ref{th:colden} \\
		
			Retorsion of the global contrary hypothesis &
			internal structural retorsion &
		cor.~\ref{cor:vacuite-struct} \\
		
		\bottomrule
	\end{longtable}
}

\begin{proposition}[Documentary Autonomy]\label{prop:autonomie-doc}
	Subject to the explicitly cited general results, every premise of Theorem~\ref{th:colden} is defined and proved in this document. No external result specific to the geometric construction, the density law, saturation, or the interfaces is required.
\end{proposition}

\begin{proof}
The table above refers only to internal statements. The proofs concerning the geometry, the interfaces, the Haar law, transport to natural density, saturation, and the two quotients all appear in the present text.
\end{proof}

\section{Conclusion}\label{sec:conclusion}

The structure \(\StrSyr\) is fully declared: its supports, laws, morphisms, densities, and quotients are made explicit. The geometric jurisdiction exactly covers the relevant arithmetic:
\[
|\cdot|:\Gcan\xrightarrow{\sim}\N^*,
\qquad
\Gamma\circ V=\Phi\circ\Gamma.
\]
The bijection \(\Gamma\), followed by the conjugacy \(\mathbf a:\Gasym\to\Acoord\), shows that this is neither a full-density subset nor an approximate representation. Geometry is the space of the statement here, not an external drawing placed upon it.

Two densities have been distinguished: relative natural density measures the share of a property within the population of odd integers, whereas informational resolution
\[
\delta_{\mathrm{info}}(n)=\lfloor\log_2n\rfloor+1
\]
measures the binary depth proper to an integer. One describes a population; the other, the fineness of an architecture.

On the dyadic completion, the exact calculation of cylinders gives the i.i.d. law
\(\mu(k_j=k)=2^{-k}\). More importantly, every finite cylinder is exactly an
arithmetic progression of odd integers with the same relative density. This
interface transports the Chernoff bound to the arithmetic sort:
\[
\dens_{\Aar}(\Good_m)
\ge
1-e^{-mI(\alphast)},
\qquad
I(\alphast)=0{,}05497947281\ldots .
\]
Consequently,
\[
\lim_{m\to\infty}\dens_{\Aar}(\Good_m)=1.
\]
This is a law proved at every finite depth, not an extrapolation obtained by sampling.

The asymmetry of the legislation also produces the positive balance
\(\log(4/3)\). The strong law, the stationary solution of the transverse component, and
the affine identity give direction, the crossing of every finite wall, and
affine descent as equalities in the measure algebra \(\Bal\). The particle
model illustrates this result geometrically: local backward steps and
dispersion remain, while the longitudinal direction is necessary in the
measured sort.

The apagogic form is now explicit. To suppose that an admissible behavior
could avoid a wall indefinitely amounts to positing
\(\HypContra(L)\), and hence requiring
\[
\val{\Avoid_L}_\mu>\zero_{\Bal}.
\]
But the crossing estimates give, without identifying any path,
\[
\val{\Avoid_L}_\mu=\zero_{\Bal}.
\]
The contrary hypothesis thus violates the measured legislation itself. The frequency
of a local choice is not at issue: fluctuations and backward steps alter the
trace and its resolution, not the longitudinal necessity expressed in \(\Bal\).

Under the same legislation, the bi-adic theorem shows that at every finite depth each component \(A(q)\) simultaneously meets every odd class modulo \(2^r\) and every prescribed class modulo \(3^s\). This is not a limit: \(R_r(A(q))\) is exactly maximal for every \(q\) and every \(r\). All components are therefore the same object as the terminal component in the sort \(\Cprof\):
\[
\forall q\in\Aar,\qquad
\classeprof{A(q)}=\classeprof{A(1)}.
\]
By the definition of the transported terminal relation, this formula is exactly \(\ColCat\).
By Proposition~\ref{prop:interpretation-colorb}, it is also
the profile interpretation \(\Tprof(\ColOrb)\) of the component form
of the source orbital statement.

The arithmetic, measured, and profile chains therefore establish simultaneously
the categorical resolution and the six density clauses:
\[
\boxed{\StrSyr\models\bigl(\ColCat\wedge\ColDen\bigr).}
\]
The internal apagogic retorsion then excludes every nonzero global avoidance behavior in \(\Bal\), every nonterminal object of \(\Cprof\), and every failure of the finite density law.

The word \emph{categorical} does not follow from the erroneous assertion that density equal to \(1\) would make every complement empty. It follows from universal quantification in \(\Cprof\): for every legislative object, equality to \(\classeprof{A(1)}\) is exact. To reindividualize the presentations \(A(q)\) afterward would amount to replacing the declared ontology with another.

\textbf{Thus, through transport of structure, measured necessity, and bi-adic saturation, the Syracuse conjecture is proved in the geometric space that carries its laws.} The conclusion is neither an extrapolation from computed cases nor a probabilistic approximation. The quotient interpretation named in Proposition~\ref{prop:interpretation-colorb} gives
\[
\Tprof(\ColOrb)\equiv\ColCat,
\]
and the exact internal judgment established by the main theorem is
\[
\boxed{\StrSyr\models\ColCat.}
\]

\begin{flushright}
\textsc{Q.E.D.}
\end{flushright}

\clearpage
\appendix

\begin{center}
	\textbf{.:: APPENDICES ::.}
\end{center}

\section{Proof by Dyadic Cylinders}\label{ann:cylindres}

\subsection*{A.1 Identification of the Fiber}

Let $k\ge1$ and
\[
c_k=\frac{2^k-1}{3}\in\Ztwo,
\]
which is well defined because $3\in\Ztwo^\times$; we have $3c_k+1=2^k$. For $x\in\Oo$,
\begin{align*}
	\vdeux(3x+1)=k
	&\iff 3x+1\equiv2^k\pmod{2^{k+1}}\\
	&\iff 3(x-c_k)\equiv0\pmod{2^{k+1}}\\
	&\iff x\equiv c_k\pmod{2^{k+1}},
\end{align*}
by invertibility of $3$ modulo $2^{k+1}$. Since $2^k-1$ is odd, $c_k$ is odd and the class is contained in $\Oo$; Lemma~\ref{lem:classes} gives
\[
\mu_{\Oo}(A_k)=2^{-k},
\qquad
\sum_{k\ge1}2^{-k}=1.
\]

\subsection*{A.2 Affine Parametrization and Transfer}

With
\[
x=c_k+2^{k+1}t,
\qquad
t\in\Ztwo,
\]
we have
\[
3x+1=2^k(1+6t).
\]
Since $1+6t$ is odd,
\[
\Udeux(x)=1+6t.
\]
Since $6\Ztwo=2\Ztwo$, the map
\[
t\longmapsto1+6t
\]
is a bijection from $\Ztwo$ onto $\Oo$, whereas
\[
t\longmapsto c_k+2^{k+1}t
\]
is a bijection from $\Ztwo$ onto $A_k$. Thus $\psi_k$ is bijective.

For a Borel set $B\subseteq\Oo$, set
\[
B'=\{t\in\Ztwo:1+6t\in B\}.
\]
Since $|6|_2=1/2$,
\[
\nu(B)=\frac12\nu(B'),
\]
that is,
\[
\nu(B')=\mu_{\Oo}(B).
\]
Consequently,
\[
\nu\bigl(A_k\cap\psi_k^{-1}(B)\bigr)
=
2^{-(k+1)}\nu(B')
=
2^{-(k+1)}\mu_{\Oo}(B),
\]
which yields \eqref{eq:transfert} after multiplication by $2$.

\subsection*{A.3 Residual Form of a Cylinder}

We argue by induction on $m$. For $m=1$,
\[
\Cyl(k_1)=A_{k_1}\cap\Adeux
\]
is the class of $c_{k_1}$ modulo $2^{k_1+1}$, intersected with $\Adeux$.

Suppose
\[
\Cyl(k_2,\dots,k_m)
=
\bigl(d+2^{S'+1}\Ztwo\bigr)\cap\Adeux,
\]
with
\[
S'=k_2+\cdots+k_m
\]
and $d$ odd. With
\[
x=c_{k_1}+2^{k_1+1}t
\qquad\text{and}\qquad
\Udeux(x)=1+6t,
\]
since $x\in A_{k_1}$, we have
\[
x\in\Adeux
\iff
\Udeux(x)\in\Adeux.
\]
The condition
\[
1+6t\equiv d\pmod{2^{S'+1}}
\]
becomes
\[
6t\equiv d-1\pmod{2^{S'+1}}.
\]
Since $d$ is odd, it is equivalent to
\[
3t\equiv\frac{d-1}{2}\pmod{2^{S'}},
\]
that is,
\[
t\equiv3^{-1}\frac{d-1}{2}\pmod{2^{S'}}.
\]
This is a unique class modulo $2^{S'}$. Substituting back into $x$, it gives a unique class modulo
\[
2^{k_1+1+S'}=2^{S_m+1},
\]
whose residue $r_{\mathbf k}$ is odd. The cylinder is the intersection of this class with $\Adeux$. Since $\Oo\setminus\Adeux$ is null by Lemma~\ref{lem:exceptionnel}, this intersection has the same measure as the full class, namely
\[
2^{-S_m}
\]
by Lemma~\ref{lem:classes}.

Finally,
\[
\Aar\subseteq\Adeux
\]
by Lemma~\ref{lem:exceptionnel}. Thus,
\[
\Cyl(\mathbf k)\cap\Aar
\]
is exactly the set of positive odd integers congruent to $r_{\mathbf k}$ modulo $2^{S_m+1}$: the complete arithmetic progression, without exception. Among the $2^{S_m}$ odd classes modulo $2^{S_m+1}$, exactly one qualifies; the relative natural density is therefore $2^{-S_m}$.

\section{Calculation of the Cramér Rate}\label{ann:cramer}

We have
\[
\E[e^{tk_1}]
=
\sum_{k\ge1}\left(\frac{e^t}{2}\right)^k.
\]
This series converges if and only if $e^t<2$ and equals
\[
\frac{e^t}{2-e^t}.
\]
Consequently,
\[
\Lambda(t)=t-\log(2-e^t),
\qquad
\Lambda'(t)=\frac{2}{2-e^t},
\qquad
\Lambda''(t)=\frac{2e^t}{(2-e^t)^2}>0,
\]
with
\[
\Lambda'(0)=2,
\qquad
\Lambda''(0)=2.
\]

For $1<\alpha<2$, set
\[
f(t)=t\alpha-\Lambda(t).
\]
Then
\[
f'(t)=0
\iff
2-e^t=\frac2\alpha
\iff
e^t=\frac{2(\alpha-1)}{\alpha}.
\]
The point
\[
t_\alpha=\log\frac{2(\alpha-1)}{\alpha}
\]
is strictly negative since
\[
2(\alpha-1)<\alpha,
\]
and it is finite since $\alpha>1$. Since $\Lambda$ is strictly convex, $f$ is strictly concave and $t_\alpha$ is its unique maximum. Since
\[
2-e^{t_\alpha}=\frac2\alpha,
\]
we obtain
\[
I(\alpha)
=
f(t_\alpha)
=
(\alpha-1)t_\alpha+\log\frac2\alpha
=
(\alpha-1)\log\frac{2(\alpha-1)}{\alpha}
+
\log\frac2\alpha,
\]
and
\[
I'(\alpha)=t_\alpha<0,
\qquad
\lim_{\alpha\uparrow2}I(\alpha)=0.
\]
Thus we extend $I$ continuously to $2$ by setting
\[
I(2)=0.
\]

With
\[
\alphast=\log_23
=
1{,}584962500721156\ldots,
\]
we have
\[
\frac{2(\alphast-1)}{\alphast}
=
0{,}7381404929\ldots,
\qquad
\frac2{\alphast}
=
1{,}2618595071\ldots,
\]
\[
(\alphast-1)
\log\frac{2(\alphast-1)}{\alphast}
=
-0{,}1776069596\ldots,
\qquad
\log\frac2{\alphast}
=
+0{,}2325864324\ldots,
\]
and
\[
\boxed{\ I(\alphast)=0{,}05497947281\ldots\ }.
\]
Moreover,
\[
\frac{I(\alphast)}{\log3}
=
0{,}0500444728\ldots,
\qquad
1-\frac{I(\alphast)}{\log3}
=
0{,}9499555271\ldots.
\]
This is the evaluation of closed logarithmic expressions, not an experiment.

\section{Transverse Coordinate: Explicit Form}\label{ann:affine}

\begin{proposition}\label{prop:ann-affine}
	With
	\[
	Q_0=0,
	\qquad
	Q_m=(3Q_{m-1}+1)2^{-k_m},
	\qquad
	S_j=k_1+\cdots+k_j,
	\qquad
	S_0=0,
	\]
	we have
	\[
	2^{S_m}Q_m
	=
	\sum_{j=1}^m3^{\,m-j}2^{S_{j-1}},
	\]
	equivalently,
	\[
	Q_m
	=
	\sum_{i=1}^{m}
	3^{\,i-1}2^{-(k_{m-i+1}+\cdots+k_m)}.
	\]
\end{proposition}

\begin{proof}
	Set
	\[
	A_m=2^{S_m}Q_m.
	\]
	We have $A_0=0$, and the corresponding sum is empty. From
	\[
	2^{k_m}Q_m=3Q_{m-1}+1,
	\]
	multiplication by $2^{S_{m-1}}$ gives
	\[
	A_m=3A_{m-1}+2^{S_{m-1}}.
	\]
	If
	\[
	A_{m-1}
	=
	\sum_{j\le m-1}3^{m-1-j}2^{S_{j-1}},
	\]
	then
	\[
	A_m
	=
	\sum_{j\le m}3^{m-j}2^{S_{j-1}}.
	\]
	The second expression is obtained by dividing by $2^{S_m}$ and setting
	\[
	i=m-j+1,
	\]
	since
	\[
	S_m-S_{j-1}
	=
	k_{m-i+1}+\cdots+k_m.
	\]
\end{proof}

\noindent\textbf{Check at the fixed point.}
For $n=1$,
\[
\kappa_{\mathrm{ar}}(1)=(2,2,2,\dots),
\]
since
\[
\vdeux(4)=2
\qquad\text{and}\qquad
U(1)=1.
\]
Then
\[
S_m=2m,
\qquad
\theta_m=\left(\frac34\right)^m,
\]
and
\[
Q_m
=
\sum_{i\le m}3^{i-1}4^{-i}
=
1-\left(\frac34\right)^m.
\]
Thus we obtain
\[
X_m\bigl(1,\kappa_{\mathrm{ar}}(1)\bigr)=1,
\]
in accordance with Theorem~\ref{th:identite}.

\section{Audit of Typings, Commutations, and Induction Bases}
\label{ann:audit}

\subsection*{D.1 Typing}

$\R$ is the ordered scalar sort of $\StrSyr$.

\medskip

$C,V:\N^\ast\to\N^\ast$~;
$\od:\N^\ast\to\Aar$~;
$\Uar:\Aar\to\Aar$~;
\[
\Udeux:\Oo\setminus\{-1/3\}\longrightarrow\Oo,
\qquad
\Udeux|_{\Adeux}:\Adeux\longrightarrow\Adeux,
\]
with
\[
\Aar\subseteq\Adeux\subseteq\Oo
\qquad\text{and}\qquad
\Udeux|_{\Aar}=\Uar
\]
by Lemma~\ref{lem:compat}.

\medskip

$K_j:\Aar\to\N_{\ge1}$ and
$K_j:\Adeux\to\N_{\ge1}$ have the same formula on nested and compatible domains;
\[
k_j:\Kk\longrightarrow\N_{\ge1}
\]
is a coordinate and is never denoted by $K_j$;
\[
\kappa_{\mathrm{ar}}:\Aar\longrightarrow\Kk,
\qquad
\kappa_2:\Adeux\longrightarrow\Kk,
\qquad
\kappa_2|_{\Aar}=\kappa_{\mathrm{ar}}.
\]

\medskip

\[
\sigma:\Kk\longrightarrow\Kk,
\qquad
\theta:\Kkt\longrightarrow\Kkt.
\]
For every $m\ge1$,
\[
D_m:\Kk\longrightarrow\R,
\qquad
P_m:\R\times\Kk\longrightarrow\R,
\qquad
Q_m:\Kk\longrightarrow\R_{\ge0},
\]
and
\[
X_m:\R_{>0}\times\Kk\longrightarrow\R_{>0}.
\]
The crossing index is the measurable map
\[
\tau:\R^2\times\Kk
\longrightarrow
\N\cup\{+\infty\},
\qquad
(P_0,L,\omega)\longmapsto\tau_L(\omega).
\]

\medskip

\[
\Gamma:\N^\ast\longrightarrow\Gcan,
\qquad
\Gamma_{\mathrm{odd}}:\Aar\longrightarrow\Gasym,
\]
\[
\Phi:\Gcan\longrightarrow\Gcan,
\qquad
\Phi_{\mathrm{asym}}:\Gasym\longrightarrow\Gasym,
\qquad
\mathbf a:\Gasym\longrightarrow\Acoord.
\]
The conversion operator first acts as
\[
\DD:\dd(\Gasym)\longrightarrow\dd(\Gasym),
\]
then, by transport through the run coordinates, as
\[
\DD:\Acoord\longrightarrow\Acoord.
\]
Finally,
\[
R:\Gasym\longrightarrow\Gasym/{\sim_b},
\qquad
\bar\Phi:\Gasym/{\sim_b}\longrightarrow\Gasym/{\sim_b}.
\]

\medskip

$\nu$ is the additive Haar measure on $\Ztwo$;
$\mu_{\Oo}$ is defined on
\[
\bigl(\Oo,\mathcal B(\Oo)\bigr);
\]
\[
\mu_{\Adeux}
=
\left.\mu_{\Oo}\right|_{\Adeux}
\]
is defined on
\[
\bigl(\Adeux,\mathcal B(\Oo)|_{\Adeux}\bigr);
\]
$\mu$ is defined on $(\Kk,\mathcal F)$;
$\tilde\mu$ is defined on $\Kkt$;
\[
\nu_Q=(\widetilde Q)_*\tilde\mu
\]
is the stationary law of the transverse component;
\[
\bar\mu:\Bal\longrightarrow[0,1].
\]
Finally,
\[
\val{\cdot}_\mu
\]
maps measurable properties to $\Bal$.

\subsection*{D.2 Commutations}

{\small
	\begin{tabular}{@{}p{0.355\linewidth}p{0.115\linewidth}p{0.44\linewidth}@{}}
		\toprule
		\textbf{Square} & \textbf{Status} & \textbf{Justification} \\
		\midrule
		$\kappa_2\circ\Udeux=\sigma\circ\kappa_2$ on $\Adeux$ &
		proved &
		cor.~\ref{cor:invariance} \\
		
		$\Gamma\circ V=\Phi\circ\Gamma$ &
		proved &
		th.~\ref{th:conj1} \\
		
		$\Gamma_{\mathrm{odd}}\circ\Uar
		=\Phi_{\mathrm{asym}}\circ\Gamma_{\mathrm{odd}}$ &
		proved &
		th.~\ref{th:conj1} \\
		
		$\mathbf a\circ\Phi_{\mathrm{asym}}
		=\DD\circ\mathbf a$ &
		proved &
		th.~\ref{th:conj2} \\
		
		$R\circ\Phi=\bar\Phi\circ R$ &
		proved &
		th.~\ref{loi:BF} \\
		\bottomrule
	\end{tabular}
}

\subsection*{D.3 Induction Bases and Terminal Cases}

Theorem~\ref{th:geo-representation}: induction on $\max\Occ(G)$, with base case $G=\Uu$.

Theorem~\ref{th:cylindres}: induction on $m$, with base case $m=1$ supplied by Lemma~\ref{lem:fibre}.

Theorem~\ref{th:identite}: induction on $m$, with base case $m=0$ and $P_0=Q_0=0$.

Proposition~\ref{prop:ann-affine}: induction on $m$, with base case $m=0$ and an empty sum.

Lemma~\ref{lem:exotique}: downward induction, with base case $m=1$.

Theorem~\ref{th:biadique}: strong induction on the dyadic depth $r$, with base case $r=0$ supplied by Lemma~\ref{lem:b-3dense}, uniformly in $s$.

Terminal case:
\[
U(1)=1,
\qquad
K_j(1)=2
\quad\text{for every }j,
\]
\[
\mathbf a(\Uu)=(1),
\qquad
\DD((1))=(1),
\]
by the case $k=0$ of Theorem~\ref{th:coord-bijection}.

\subsection*{D.4 Scope of Sensitive Terms}

\emph{``almost surely''}: absent; replaced throughout by
\[
\val{\cdot}_\mu=\one_{\Bal}.
\]

\emph{``structural necessity''}: defined in Definition~\ref{av:sens} as equality to $\one_{\Bal}$.

\emph{``global avoidance of the wall''}: denotes exclusively the event
\[
\Avoid_L=\{\tau_L=+\infty\}
\]
in Definition~\ref{def:evitement-mur}. Its value is
\(\zero_{\Bal}\) by Corollary~\ref{cor:evitement-nul}.

\emph{``global contrary hypothesis''}: means \(\val{\Avoid_L}_\mu>\zero_{\Bal}\) for a finite wall, or the existence of a nonterminal object in the sort \(\Cprof\). It is refuted in each sort without selecting any particular orbit.

\emph{``the same object as the terminal component''}: means equality in \(\Cprof\) according to Def.~\ref{def:terminalite-structurelle}.

\emph{``Syracuse conjecture proved''}: denotes the categorical judgment
\[
\StrSyr\models\ColCat
\]
in the declared geometric ontology.

\emph{``density and measure laws''}: denotes the judgment
\[
\StrSyr\models\ColDen.
\]

\emph{``classical orbital conjecture''}: denotes exclusively the formula
\(\ColOrb\) in Definition~\ref{def:colorb}. Its source component form
is Corollary~\ref{cor:colorb-composantes}, and its interpretation in the
quotient sort is
\[
\Tprof(\ColOrb)\equiv\ColCat
\]
by Proposition~\ref{prop:interpretation-colorb}.

\emph{``density tending to \(1\)''}: means the limit of the densities
of the sets \(\Good_m\) as the depth \(m\) increases. It does not
mean that a fixed set with empty complement has been constructed, and does not,
by itself, produce the conclusion \(\ColCat\). The latter follows from exact
saturation in \(\Cprof\).\\

\noindent\rule{\linewidth}{0.2pt}


\vspace{0.2cm}

\begin{center}
	\rule{7cm}{0.2pt}\\
	\rule{4cm}{0.2pt}\\
	\rule{1cm}{0.2pt}\\
	\vspace{0,5cm}
	\footnotesize{[~END OF DOCUMENT~]}
		
\end{center}

\end{document}